\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem{question}[theorem]{Question}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\D}{\mathbb{D}}          
\newcommand{\dd}{\mathrm{d}}
\newcommand{\cone}{C}                
\newcommand{\inter}{\operatorname{int}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\range}{\operatorname{ran}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Lap}{\mathcal{L}}       
\newcommand{\pre}{\preceq}
\newcommand{\Aone}[1]{\textup{(A1$_{#1}$)}}
\newcommand{\Atwo}[1]{\textup{(A2$_{#1}$)}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\hypersetup{pdfauthor={Sai Vemprala},pdftitle={One counting rule picks out the light cone and complex quantum theory}}

\title{One counting rule picks out the light cone\\ and complex quantum theory}
\author{Sai Vemprala}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
One counting rule picks out the light cone of four-dimensional spacetime and, among the known candidates, the complex
numbers of quantum theory. Records form a convex cone, the elementary records are its extreme rays, and a nonzero
measure on them counts the elementary records below a given record. The rule says: test a record against a probe of
$k-1$ elementary records by pooling each of its parts with the probe and adding the counts; the total must not depend
on how the record was divided into parts. A side condition excludes degenerate cases: almost every pool of $k$
elementary records is an interior record. For $k=2$, with no family of cones assumed, the rule and its side condition
force dimension four, the Lorentz cone, and the measure given by the retarded solution of the wave equation. For
every $k$, the positive semidefinite $k\times k$ complex Hermitian matrices obey the rule, the count is
$(\pi^k/k!)\det$, and for a probe that is an orthonormal frame with one member removed the count fractions are the
Born probabilities. Among all symmetric cones, which include the state spaces of real, complex, quaternionic and
exceptional quantum theory and the Lorentz cones of every dimension, the rule and its side condition hold only in the
complex case, and together they fix the size $k$. Size two is the only size whose cone is a light cone, and in every
size any two elementary records that are not proportional span a four-dimensional light cone. At size two the measure
need not be given. Take any closed pointed convex cone with interior in which some two elementary records pool to an
interior record. Suppose that the normalised limit of the expected number of links of a random sample of the order of
the cone exists, and let the count be this limit. Then the rule again forces the four-dimensional Lorentz cone. At
size three this link count does not select the complex numbers: the real cone obeys the rule and the complex cone
does not. With a companion result, an order that comes from a continuous field of cones, whose intervals all have the
same sample statistics and whose cone at one point obeys the rule for links, has Lorentzian light cones and the
statistics of flat spacetime of dimension $3+1$. Whether the rule forces complex quantum theory for $k\ge3$ when no
family is assumed is open. There is no dynamics and no gravity. AI systems found, wrote and refereed the proofs; no
human expert has read them.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection*{The rule}

Suppose that what has happened is kept as \emph{records}. Two records can be pooled into one, and a record can be
scaled by a positive number. Some records are \emph{elementary}: they cannot be divided, except into multiples of
themselves. Every record is a pool of elementary records, usually in many ways. Suppose also that elementary records
can be counted. Then every record $x$ has a \emph{count} $M(x)$: the amount of elementary records that lie below $x$,
that is, that can be completed to $x$ by pooling with a further record.

In mathematical terms, the records form a closed, pointed, generating convex cone $\cone$ in a real vector space of
finite dimension $n$. The elementary records are the nonzero points on the extreme rays of $\cone$. Counting is done by
a nonzero positive Radon measure $\nu$ that is concentrated on the elementary records, and $M(x)=\nu([0,x])$, where
$[0,x]$ is the set of records $z$ such that $x-z$ is also a record. Nothing else is given: no metric, no splitting into
space and time, no group and no Hilbert space. Section~\ref{sec:setting} has the details.

We study one rule for counts. Fix an integer $k\ge2$, the \emph{size}. Take a record $x$ and divide it into
elementary parts, $x=a_1+\dots+a_m$. Take a \emph{probe} of $k-1$ elementary records $b_2,\dots,b_k$. Pool each part
with the probe and add the counts:
\[
 \sum_{i=1}^mM(a_i+b_2+\dots+b_k).
\]
The rule \Atwo{k} says that this number depends on $x$ and on the probe, but not on how $x$ was divided. It comes with
a condition \Aone{k} that excludes degenerate cases: almost every pool of $k$ elementary records is an interior point of
$\cone$.

\subsection*{Results}

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Size two gives the light cone} (Theorem~\ref{thm:two}). If \Aone{2} and \Atwo{2} hold, then $n=4$, and
in suitable linear coordinates the cone is the Lorentz cone $\{t\ge|z|\}$, the count is $c\,(t^2-|z|^2)$ with some
$c>0$, and $\nu$ is $8c$ times the retarded
fundamental solution of the wave equation in $3+1$ dimensions. No family of cones is assumed. The count fractions
are the probabilities of a quantum two-level system (Proposition~\ref{prop:qubit}).
\item \emph{Complex quantum theory obeys the rule in every size} (Theorem~\ref{thm:complex}). For every $k\ge2$ the
cone of positive semidefinite $k\times k$ complex Hermitian matrices, with the image of Lebesgue measure under
$v\mapsto vv^*$, satisfies \Aone{k} and \Atwo{k}. The count is $(\pi^k/k!)\det$. If the probe is an orthonormal
frame with one member removed, the count, divided by the total over the frame, is the Born probability of the removed
member.
\item \emph{The other candidates fail} (Theorem~\ref{thm:symmetric}, Proposition~\ref{prop:lists},
Corollary~\ref{cor:candidates}). Let $\cone$ be any symmetric cone of dimension at least two, $\nu$ any nonzero measure
on its elementary records and $k$ any size. If \Aone{k} and \Atwo{k} hold, then $\cone$ is the complex cone of item~(2) and $\nu$ is a multiple of its measure.
So real quantum theory, quaternionic quantum theory, the exceptional cone of $3\times3$ octonionic matrices and the
Lorentz cones of every dimension other than four are excluded.
\item \emph{The rule fixes its own size} (Lemma~\ref{lem:basic}). If the rule holds at size $k$ and some pool of $k$
elementary records has a positive count, then $k$ is the least number of elementary records whose pool can have a
positive count. So for a given pair $(\cone,\nu)$ the form $T$ of Lemma~\ref{lem:basic} is nonzero for at most one
size.
\item \emph{Size two is the spacetime case} (Proposition~\ref{prop:spacetime}). Among the complex cones, $k=2$ is
the only one that is a light cone, the only one in which every nonzero boundary record is elementary, the only one with a
quadratic count, and the only one for which a nonzero multiple of the measure is a fundamental solution of a
second-order differential operator with constant coefficients. In every size, two non-proportional
elementary records span a face that is a four-dimensional light cone.
\item \emph{At size two the measure need not be given} (Theorems~\ref{thm:links} and~\ref{thm:linksnull}). Let
$\cone$ be any closed, pointed, generating convex cone in $\R^n$, $n\ge2$, and order $\R^n$ by it. Take a Poisson
sample, and let the count of a step be the normalised limit, as the density grows, of the expected number of sample
points in the interval of the step that are linked to its lower end. Suppose that this limit exists, that some two
elementary records have an interior sum, and that the count satisfies the rule of size two. Then $n=4$ and, in
suitable linear coordinates, $\cone$ is the Lorentz cone. The condition on two elementary records can be dropped if the rule is imposed for all steps of zero
volume. For the Lorentz cone the count is the count of item~(1). No smoothness of the cone is assumed. At size three
the link count does not behave like the counts of items~(2) and~(3); see Remark~\ref{rem:linksizes}.
\item \emph{From a self-similar order} (Theorem~\ref{thm:selfsimilar}, Corollary~\ref{cor:metric}). Let an order on
an open subset of $\R^n$ come from a continuous field of cones, in the sense of \cite{Plane}, and let almost all its
intervals have the same sample laws. If the rule of item~(6) holds for the cone at one point, then $n=4$, all the
cones are Lorentz cones, and the sample laws are those of a causal diamond of Minkowski spacetime of dimension $3+1$.
Without self-similarity, the rule at every point gives a continuous Lorentzian metric, unique up to multiplication by
a positive continuous function.
\end{enumerate}

In items (1) and (3) the rule comes down to the same number. For lists of vectors over the real numbers, the complex
numbers or the quaternions, doubling one elementary record multiplies the count by $2^{d/2}$, where $d=1,2,4$ is the
real dimension of the scalars, and the rule needs the factor $2$. For the Lorentz cone of dimension $n$ the
corresponding number is $d=n-2$. So the rule says $d=2$ both times: complex scalars in one reading, and three space
dimensions with one time dimension in the other.

\subsection*{What is new and what is not}

The analysis behind items (2) and (3) is classical. The measures that appear are Riesz distributions of symmetric
cones \cite{Riesz,Gin,FK}, and the last step of Theorem~\ref{thm:symmetric} can be taken from Gindikin's theorem on
their positivity. The closest earlier results to items~(1) and~(6) are two preprints of Barbu \cite{Barbu1,Barbu2},
posted on 27 December 2026. For cones over a convex body whose boundary is $C^3$ with positive curvature, they obtain
$3+1$ dimensions and the ellipsoidal cone from limits of counts of two-link paths in a Poisson sample; in that class
Barbu was first. This paper is also not the first to obtain both $3+1$ dimensions and complex quantum theory from a
single starting point \cite{SK,Ung}, and the conclusions of item~(3), that the complex case is the only one among
symmetric cones and dimension four the only one among Lorentz cones, were reached in \cite{Ung} from a different
principle, which also allows classical systems. Item~(6) uses the same objects as \cite{Barbu1}, the links of a
Poisson sample of a cone order, and the growth of the one-link count in the Lorentz cone, with its constant
$3\sqrt\pi$, is already there. In \cite{Barbu1} the hypothesis is that the number of two-link paths divided by the
number of points tends to one finite positive constant, the same for every interval; here the hypotheses are that
the normalised one-link count has a limit, the rule for this limit, and the condition on two elementary records; no
smoothness or strict convexity of the cone is assumed.
Section~\ref{sec:related} compares these works with ours.

We have not found the following in the literature we searched: the rule \Atwo{k} itself; Theorem~\ref{thm:two}, which
has an exact identity as hypothesis, allows arbitrary cones and has the measure as an unknown; the fact that the rule
fixes its size; Theorem~\ref{thm:symmetric}, where the new step is the passage from the rule to the Laplace
transform of $\nu$; and Theorem~\ref{thm:links}, whose conclusion was obtained earlier in \cite{Barbu1}, for the cones
of the class above, by a different criterion.

\subsection*{What is not shown}

\begin{itemize}
\item The setting is assumed, not derived. That records can be added and scaled is structure put in at the start.
Section~\ref{sec:links} removes the measure at size two, and for self-similar orders that come from a continuous
field of cones it takes the cone from the order by the theorem of \cite{Plane}. It still needs a continuous field of cones, and the rule is imposed on the
cone at a point, not on the order itself. We do not derive the setting from an order relation between discrete events
alone.
\item For $k\ge3$ we do not know whether the rule forces the complex cone when no family of cones is assumed. This is
Question~\ref{q:converse}.
\item Proposition~\ref{prop:spacetime} says how size two differs from the other sizes. It does not explain why
spacetime should be the size-two case.
\item There is one cone of records. There is no dynamics, no curvature, no gravity and no composite system.
\item No human expert has read the proofs. Section~\ref{sec:status} says what has been checked and how.
\end{itemize}

\subsection*{Plan}

Section~\ref{sec:setting} sets up records, counts and the rule, and proves the general consequences of the rule.
Section~\ref{sec:two} treats size two. Section~\ref{sec:complex} treats the complex cones of every size, and
Section~\ref{sec:others} the other symmetric cones. Section~\ref{sec:spacetime} compares size two with the larger
sizes. Section~\ref{sec:links} replaces the measure by the links of a random order and applies the result to orders
that are not flat. Section~\ref{sec:open} states the open question. Section~\ref{sec:related} discusses related work, and
Section~\ref{sec:status} the checks and the status of the proofs.

\section{Records, counts and the rule}\label{sec:setting}

\subsection{Records}

Let $E$ be a real vector space of finite dimension $n\ge2$. Let $\cone\subset E$ be a closed convex cone that
is \emph{pointed}, meaning $\cone\cap(-\cone)=\{0\}$, and \emph{generating}, meaning $\cone-\cone=E$. The
elements of $\cone$ are called \emph{records}. Adding two records is called pooling them. We write $x\pre y$
if $y-x\in\cone$. No metric, no splitting into space and time, and no group is part of the data.

Since $\cone$ is closed and pointed, there is a linear functional $\ell$ on $E$ with $\ell(x)>0$ for every
$x\in\cone\setminus\{0\}$; this is a standard fact \cite{Rock}. We fix one such $\ell$ in this subsection. By
compactness of the unit sphere of a norm $|\cdot|$ on $E$, there is $\kappa>0$ with $\ell(x)\ge\kappa|x|$ on
$\cone$. Hence $\{z\in\cone:\ell(z)\le r\}$ is compact for every $r\ge0$.

The interval below a record $x$ is
\[
 [0,x]=\{z\in\cone: x-z\in\cone\}.
\]
It is compact. Indeed it is the intersection of the closed sets $\cone$ and $x-\cone$, and if $z\in[0,x]$ then
$\ell(x)-\ell(z)=\ell(x-z)\ge0$, so $[0,x]$ is contained in the compact set $\{z\in\cone:\ell(z)\le\ell(x)\}$.

A nonzero record $a$ is called \emph{elementary} if, whenever $a=y+z$ with $y,z\in\cone$, both $y$ and $z$ are
nonnegative multiples of $a$. In other words, $a$ lies on an extreme ray of $\cone$. A positive multiple of an
elementary record is elementary. We write $\mathcal E$ for the set of elementary records.

Put $K=\{x\in\cone:\ell(x)=1\}$. This is a compact convex set, and every nonzero record is a positive multiple
of a point of $K$. A point $p\in K$ is elementary if and only if it is an extreme point of $K$. To see this, let
$p$ be extreme and let $p=y+z$ with $y,z\in\cone\setminus\{0\}$. Then
\[
 p=\ell(y)\,\frac{y}{\ell(y)}+\ell(z)\,\frac{z}{\ell(z)},\qquad \ell(y)+\ell(z)=1,
\]
is a convex combination of two points of $K$ with positive weights, so both points equal $p$. Hence $y=\ell(y)p$ and
$z=\ell(z)p$. If $y=0$ or $z=0$, the other summand is $p$ itself. So $p$ is elementary. Conversely, let
$p$ be elementary and let $p=\theta u+(1-\theta)v$ with $u,v\in K$ and $0<\theta<1$. Then $\theta u$ and
$(1-\theta)v$ are multiples of $p$, and $\ell(u)=\ell(v)=\ell(p)=1$ gives $u=v=p$.

By Minkowski's theorem every point of $K$ is a convex combination of finitely many extreme points of $K$
\cite{Rock}. Hence every record is a finite sum of elementary records. The record $0$ is the empty sum, and it
has no other decomposition because $\cone$ is pointed. An expression $x=\sum_ia_i$ with finitely many
elementary records $a_i$ is called an \emph{elementary decomposition} of $x$. Since $E=\cone-\cone$, the
elementary records span $E$.

The set $\mathcal E$ is a Borel set. Indeed the extreme points of a compact convex set in finite dimension form
a $G_\delta$ set, and $\mathcal E$ is the preimage of the set of extreme points of $K$ under the continuous map
$x\mapsto x/\ell(x)$ on $\cone\setminus\{0\}$.

A \emph{face} of $\cone$ is a nonempty convex cone $F\subset\cone$ that contains $0$ and has the following
property: if $y,z\in\cone$ and $y+z\in F$, then $y\in F$ and $z\in F$. A face is \emph{proper} if $F\ne\cone$.
We shall use three simple facts.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item Let $\ell'$ be a linear functional with $\ell'\ge0$ on $\cone$. Then $\cone\cap\ker\ell'$ is a face.
 Indeed, if $\ell'(y+z)=0$ with $\ell'(y),\ell'(z)\ge0$, then $\ell'(y)=\ell'(z)=0$. If $\ell'\ne0$, this face
 is proper because $\cone$ spans $E$.
\item Every face satisfies $F=\cone\cap\operatorname{span}F$. In particular faces are closed. To prove this,
 let $x\in\cone\cap\operatorname{span}F$ and choose $f$ in the relative interior of $F$, that is, in the
 interior of $F$ as a subset of $\operatorname{span}F$. Then $f-\varepsilon x\in F$ for some $\varepsilon>0$. So
 $f=(f-\varepsilon x)+\varepsilon x$ is a sum of two records and lies in $F$. Hence $\varepsilon x\in F$ and
 $x\in F$.
\item A proper face is contained in the boundary $\partial\cone$. Indeed, suppose that a face $F$ contains a
 point $x\in\inter\cone$, and let $y\in\cone$. Then $x-\varepsilon y\in\cone$ for some $\varepsilon>0$, so
 $x=(x-\varepsilon y)+\varepsilon y$ gives $y\in F$. Hence $F=\cone$.
\end{enumerate}

\subsection{Counts}

Let $\nu$ be a nonzero positive Radon measure on $E$; in particular $\nu$ is finite on compact sets. We assume
that
\[
 \nu(E\setminus\mathcal E)=0
\]
and say that $\nu$ is \emph{concentrated on elementary records}. The \emph{completion count} is the function
\[
 M(x)=\nu([0,x])\quad(x\in\cone),\qquad M(x)=0\quad(x\in E\setminus\cone).
\]
In words, $M(x)$ counts the elementary records that can still be pooled with some record to give $x$.

The count is finite because $[0,x]$ is compact. It is monotone on $\cone$: if $x\pre y$ and $z\in[0,x]$, then
$y-z=(y-x)+(x-z)\in\cone$, so $[0,x]\subset[0,y]$ and $M(x)\le M(y)$. Let $\mathbf 1_\cone$ be the indicator
function of $\cone$. Then
\begin{equation}\label{eq:A-conv}
 M(x)=\int_E\mathbf 1_\cone(x-z)\,\dd\nu(z)\qquad\text{for all }x\in E,
\end{equation}
that is, $M=\nu*\mathbf 1_\cone$. Indeed $\nu$ is concentrated on $\cone$. For $x\in\cone$ and $z\in\cone$ the
integrand is the indicator function of $[0,x]$. For $x\notin\cone$ the integrand vanishes at every $z\in\cone$,
because $z\in\cone$ and $x-z\in\cone$ would give $x\in\cone$.

\subsection{The rule}

Fix an integer $k\ge2$, called the \emph{size}. We consider two conditions on the pair $(\cone,\nu)$.
\begin{itemize}[leftmargin=3.6em]
\item[\Aone{k}] For $\nu^{\otimes k}$-almost every $(a_1,\dots,a_k)$ the sum $a_1+\dots+a_k$ lies in
 $\inter\cone$.
\item[\Atwo{k}] For all elementary records $b_2,\dots,b_k$, and for all finite families of elementary records
 $(a_i)$ and $(a'_j)$ with $\sum_ia_i=\sum_ja'_j$,
 \[
  \sum_iM(a_i+b_2+\dots+b_k)=\sum_jM(a'_j+b_2+\dots+b_k).
 \]
\end{itemize}
Condition \Atwo{k} can be read as follows. A record $x$ is tested against a \emph{probe} $b_2,\dots,b_k$ by
pooling each of its parts with the probe and adding the counts. The result must not depend on how $x$ was
divided into parts. For $k=2$ the probe is one elementary record.

\begin{remark}\label{rem:cover}
A record $x$ lies in $\inter\cone$ if and only if for every record $y$ there is an integer $m\ge1$ with
$y\pre mx$. To prove this, let first $x\in\inter\cone$ and $y\in\cone$. Since $x-y/m\to x$ as $m\to\infty$ and
$\inter\cone$ is open, $x-y/m\in\cone$ for large $m$, and then $mx-y\in\cone$. Now let $x\in\partial\cone$. Then
$x$ lies in a supporting hyperplane: there is a linear functional $\ell'\ne0$ with $\ell'\ge0$ on $\cone$ and
$\ell'(x)=0$. If $y\pre mx$, then $0\le\ell'(y)\le m\ell'(x)=0$. This fails for $y\in\inter\cone$, because a
nonzero linear functional that is nonnegative on $\cone$ is positive on $\inter\cone$. The interior is not empty
because $\cone$ is convex and generating.

So \Aone{k} says that almost every $k$ elementary records pool to a record that covers every record after enough
repetitions.
\end{remark}

\begin{lemma}[Consequences of the rule]\label{lem:basic}
Assume \Atwo{k}. Then the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a unique symmetric $k$-linear form $T$ on $E$ with
 \[
  T(a_1,\dots,a_k)=M(a_1+\dots+a_k)\qquad\text{for all elementary }a_1,\dots,a_k.
 \]
 It is nonnegative on $\cone^k$.
\item $M(y)=0$ whenever $y$ is a sum of fewer than $k$ elementary records. In particular $\nu$ gives measure zero
 to every extreme ray, and to the smallest face of $\cone$ containing such a $y$.
\item If $T\ne0$, then $k$ is the least number $j$ such that some sum of $j$ elementary records has a positive
 count. So the size is not a free parameter: at most one size can have a nonzero form.
\item If also \Aone{k} holds, then every proper face of $\cone$ has $\nu$-measure zero, $M=0$ on
 $\partial\cone$, and there are elementary $a_1,\dots,a_k$ with $a_1+\dots+a_k\in\inter\cone$ and
 $T(a_1,\dots,a_k)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix elementary records $b_2,\dots,b_k$. For $x\in\cone$ and any elementary decomposition $x=\sum_ia_i$ put
\[
 S(x)=\sum_iM(a_i+b_2+\dots+b_k).
\]
By \Atwo{k} the number $S(x)$ does not depend on the decomposition, and $S(0)=0$. If $x=\sum_ia_i$ and
$x'=\sum_ja'_j$ are elementary decompositions, then the two families together form an elementary decomposition of
$x+x'$. Hence
\[
 S(x+x')=S(x)+S(x')\qquad(x,x'\in\cone).
\]
Clearly $S\ge0$. So $x\pre y$ gives $S(y)=S(x)+S(y-x)\ge S(x)$. Additivity gives $S(mx)=mS(x)$ for integers
$m\ge1$. Applied to $x/m$ it gives $S(x/m)=S(x)/m$, and therefore $S(qx)=qS(x)$ for every rational $q>0$. Let
$s>0$ be real and let $q<s<q'$ with $q,q'$ rational and positive. Then $qx\pre sx\pre q'x$, so
\[
 qS(x)=S(qx)\le S(sx)\le S(q'x)=q'S(x).
\]
Letting $q\to s$ and $q'\to s$ we get $S(sx)=sS(x)$. Thus $S$ is additive and positively homogeneous on $\cone$.

Now let $x_1,\dots,x_k\in\cone$ with elementary decompositions $x_j=\sum_ia^j_i$. Put
\[
 T(x_1,\dots,x_k)=\sum_{i_1,\dots,i_k}M\bigl(a^1_{i_1}+\dots+a^k_{i_k}\bigr).
\]
Fix $i_2,\dots,i_k$. The inner sum over $i_1$ is the number $S(x_1)$ for the probe
$a^2_{i_2},\dots,a^k_{i_k}$. So it does not change when the decomposition of $x_1$ is replaced by another one,
the other decompositions being kept. The summand is symmetric in its $k$ arguments, so the same holds for every
slot. Any choice of $k$ decompositions can be changed into any other choice by changing one of them at a time.
Hence $T$ is well defined on $\cone^k$. It is symmetric and nonnegative. For fixed decompositions of
$x_2,\dots,x_k$ it is a finite sum of functions $S(x_1)$, so it is additive and positively homogeneous in $x_1$,
and by symmetry in every slot.

We extend $T$ to $E$. Every $u\in E$ has the form $u=x-x'$ with $x,x'\in\cone$. Let $f$ be an additive and
positively homogeneous function on $\cone$, and put $f(u)=f(x)-f(x')$. This is well defined, because
$x-x'=y-y'$ means $x+y'=y+x'$ and hence $f(x)+f(y')=f(y)+f(x')$. The extended function is additive, it is
positively homogeneous, and $f(-u)=-f(u)$, so it is linear. Applying this extension in the first slot, then in
the second slot, and so on, we obtain a $k$-linear form on $E$, again called $T$. Each step is allowed: after the
extension in some slots, the function is a difference of functions that are additive and positively homogeneous on
$\cone$ in each remaining slot, so it has the same two properties there. The form is given by the alternating
sum
\[
 T(x_1^0-x_1^1,\dots,x_k^0-x_k^1)=\sum_{\epsilon\in\{0,1\}^k}(-1)^{\epsilon_1+\dots+\epsilon_k}\,
 T(x_1^{\epsilon_1},\dots,x_k^{\epsilon_k}),\qquad x_j^0,x_j^1\in\cone,
\]
which shows that it is symmetric. If all $x_j=a_j$ are elementary, the one-term decompositions give
$T(a_1,\dots,a_k)=M(a_1+\dots+a_k)$. The form is unique because a $k$-linear form is determined by its values on
a spanning set, and the elementary records span $E$.

(b) First let $y=b_2+\dots+b_k$ with elementary $b_i$. Let $a$ be elementary and $s>0$. Then $y\pre sa+y$, and
$sa$ is elementary. By monotonicity and (a),
\[
 0\le M(y)\le M(sa+b_2+\dots+b_k)=T(sa,b_2,\dots,b_k)=s\,T(a,b_2,\dots,b_k).
\]
The right side tends to $0$ as $s\to0$, so $M(y)=0$. Next let $y$ be a sum of $j$ elementary records with
$1\le j<k-1$. Replace one of them, say $b$, by the two elementary records $\tfrac12b$ and $\tfrac12b$. This raises
the number of terms by one and does not change $y$. After $k-1-j$ such steps $y$ is a sum of $k-1$ elementary
records, and $M(y)=0$ by the first case. Finally, for $y=0$ (the empty sum) we have
$M(0)=\nu(\{0\})=0$, because $0$ is not elementary.

Let $a$ be elementary and $t>0$. If $z\in[0,ta]$, then $ta=z+(ta-z)$ is a sum of two records. Since $ta$ is
elementary, $z=sa$ and $ta-z=(t-s)a$ with $s\ge0$ and $t-s\ge0$. Hence $[0,ta]=\{sa:0\le s\le t\}$. The record
$ta$ is a sum of one elementary record, and $1<k$. So $\nu(\{sa:0\le s\le t\})=M(ta)=0$. Letting $t\to\infty$
through the integers we see that the ray through $a$ has measure zero.

Let $y$ be a sum of fewer than $k$ elementary records, and put
\[
 F_y=\{z\in\cone: z\pre ty\text{ for some }t>0\}=\bigcup_{m\ge1}[0,my].
\]
The two descriptions agree because $ty\pre my$ for integers $m\ge t$. The set $F_y$ is a convex cone: if
$z\pre ty$ and $z'\pre t'y$, then $z+z'\pre(t+t')y$, and $sz\pre sty$ for $s>0$. It is a face: if $u,v\in\cone$ and
$u+v\pre ty$, then $u\pre u+v\pre ty$, and likewise for $v$. Every face $G$ containing $y$ contains $F_y$: if
$z\pre ty$, then $ty=z+(ty-z)$ lies in $G$, so $z\in G$. Hence $F_y$ is the smallest face containing $y$. For
each $m$ the record $my$ is again a sum of fewer than $k$ elementary records, so $\nu([0,my])=M(my)=0$. The sets
$[0,my]$ increase with $m$, and therefore $\nu(F_y)=\lim_{m\to\infty}M(my)=0$.

(c) By (b) no sum of fewer than $k$ elementary records has a positive count. Let $T\ne0$. Since the elementary
records span $E$, there are elementary $a_1,\dots,a_k$ with $T(a_1,\dots,a_k)\ne0$, and then
$M(a_1+\dots+a_k)=T(a_1,\dots,a_k)>0$. This proves the first statement. For the second, suppose that \Atwo{j} also
holds for some $j$ with $2\le j<k$, and let $T_j$ be its form. For elementary $a_1,\dots,a_j$ we have
$T_j(a_1,\dots,a_j)=M(a_1+\dots+a_j)=0$ by (b) for size $k$. Since the elementary records span $E$, $T_j=0$. So
two different sizes cannot both have a nonzero form.

(d) Let $F$ be a proper face. It is closed by (P2), hence a Borel set. If $\nu(F)>0$, then
$\nu^{\otimes k}(F^k)=\nu(F)^k>0$. For $(a_1,\dots,a_k)\in F^k$ the sum $a_1+\dots+a_k$ lies in $F$, and
$F\subset\partial\cone$ by (P3). This contradicts \Aone{k}. Hence $\nu(F)=0$.

Let $y\in\partial\cone$. Take a linear functional $\ell'\ne0$ with $\ell'\ge0$ on $\cone$ and $\ell'(y)=0$. By
(P1) the set $F=\cone\cap\ker\ell'$ is a proper face. If $z\in[0,y]$, then $0\le\ell'(z)\le\ell'(y)=0$, so
$z\in F$. Hence $[0,y]\subset F$ and $M(y)\le\nu(F)=0$.

The measure $\nu$ is $\sigma$-finite and $\nu(E\setminus\mathcal E)=0$. So $\nu^{\otimes k}$-almost every tuple
consists of elementary records. Since $\nu\ne0$, also $\nu^{\otimes k}\ne0$. By \Aone{k} there are therefore
elementary $a_1,\dots,a_k$ with $p=a_1+\dots+a_k\in\inter\cone$. By Remark~\ref{rem:cover} every record lies in
$[0,mp]$ for some integer $m\ge1$, and these intervals increase with $m$. So $M(mp)\to\nu(\cone)>0$ as
$m\to\infty$, and $M(mp)>0$ for some $m$. The records $ma_i$ are elementary, and
\[
 m^kT(a_1,\dots,a_k)=T(ma_1,\dots,ma_k)=M(ma_1+\dots+ma_k)=M(mp)>0.
\]
Hence $T(a_1,\dots,a_k)>0$.
\end{proof}
\section{Size two: the light cone}\label{sec:two}

In this section $k=2$. For $x=(t,z)\in\R\times\R^{n-1}$ and $x'=(t',z')$ we write
\[
 Q_0(x)=t^2-|z|^2,\qquad \eta(x,x')=tt'-z\cdot z',
\]
so that $Q_0(x)=\eta(x,x)$. The set $\{(t,z):t\ge|z|\}$ is called the \emph{Lorentz cone} of dimension $n$. A
vector $(t,z)$ is called \emph{null} if it is nonzero and $t=|z|$.

For $n=4$ the symbol $\mathbf 1_{t>0}\,\delta(t^2-|z|^2)\,\dd t\,\dd^3z$ denotes the measure $\nu_0$ on
$\R\times\R^3$ with
\begin{equation}\label{eq:A-nu0}
 \int f\,\dd\nu_0=\int_{\R^3}f(|z|,z)\,\frac{\dd^3z}{2|z|}
\end{equation}
for every continuous function $f$ with compact support. This is the usual meaning of the symbol: for $z\ne0$ and
$t>0$ the function $t\mapsto t^2-|z|^2$ has the single zero $t=|z|$, with derivative $2|z|$ there. The function
$1/(2|z|)$ is locally integrable on $\R^3$, so $\nu_0$ is a Radon measure. It is the image of the measure
$\dd^3z/(2|z|)$ on $\R^3$ under the map $z\mapsto(|z|,z)$.

\begin{theorem}[Reconstruction at size two]\label{thm:two}
Let $(\cone,\nu)$ be as in Section~\ref{sec:setting} and assume \Aone{2} and \Atwo{2}. Then $n=4$, and in
suitable linear coordinates $(t,z)\in\R\times\R^3$, with some $c>0$,
\[
 \cone=\{(t,z):t\ge|z|\},\qquad M(t,z)=c\,(t^2-|z|^2)\ \text{ on }\cone,\qquad
 \nu=\frac{4c}{\pi}\,\mathbf 1_{t>0}\,\delta(t^2-|z|^2)\,\dd t\,\dd^3z .
\]
Conversely these data satisfy \Aone{2} and \Atwo{2}. The measure $\nu$ equals $8c$ times the retarded
fundamental solution $\delta(t-|z|)/(4\pi|z|)$ of the wave operator $\partial_t^2-\Delta_z$.
\end{theorem}

\begin{proof}
\emph{Step 1. A bilinear form.}
Let $B=T$ be the form of Lemma~\ref{lem:basic}(a) for $k=2$. It is a symmetric bilinear form on $E$ with
\begin{equation}\label{eq:A-B}
 B\ge0\ \text{ on }\cone\times\cone,\qquad B(a,b)=M(a+b)\ \text{ for elementary }a,b.
\end{equation}
By Lemma~\ref{lem:basic}(d) every proper face of $\cone$ has $\nu$-measure zero, $M=0$ on $\partial\cone$, and
there are elementary $a,b$ with $p=a+b\in\inter\cone$ and $B(a,b)>0$.

We claim that
\begin{equation}\label{eq:A-sign}
 B(x,x)>0\ \text{ for }x\in\inter\cone,\qquad B(y,y)=0\ \text{ for }y\in\partial\cone .
\end{equation}
Let $x\in\inter\cone$. Choose $\varepsilon>0$ with $r=x-\varepsilon p\in\cone$. Since $B\ge0$ on
$\cone\times\cone$,
\[
 B(x,x)=\varepsilon^2B(p,p)+2\varepsilon B(p,r)+B(r,r)\ge\varepsilon^2B(p,p)
\]
and
\[
 B(p,p)=B(a,a)+2B(a,b)+B(b,b)\ge2B(a,b).
\]
Hence $B(x,x)\ge2\varepsilon^2B(a,b)>0$.

Let $y\in\partial\cone$. By a supporting functional we get, as in the proof of Lemma~\ref{lem:basic}(d), a proper
face $F$ with $[0,y]\subset F$. Let $y=\sum_ia_i$ be an elementary decomposition. Each $a_i\pre y$, so $a_i\in F$
and $a_i+a_j\in F\subset\partial\cone$ for all $i,j$. Since $M=0$ on $\partial\cone$,
\[
 B(y,y)=\sum_{i,j}B(a_i,a_j)=\sum_{i,j}M(a_i+a_j)=0 .
\]

\emph{Step 2. The shape of the cone.}
Put $Q(x)=\tfrac12B(x,x)$. By \eqref{eq:A-sign}, $Q>0$ on $\inter\cone$ and $Q=0$ on $\partial\cone$. Fix
$e\in\inter\cone$ and let
\[
 H=\{v\in E:B(e,v)=0\}.
\]
Since $B(e,e)>0$, $H$ is a linear subspace of dimension $n-1\ge1$, $e\notin H$, and $E=\R e\oplus H$. For
$v\in H$ and $s\in\R$,
\begin{equation}\label{eq:A-line}
 Q(e+sv)=Q(e)+s\,B(e,v)+s^2Q(v)=Q(e)+s^2Q(v).
\end{equation}

Let $0\ne v\in H$ and $I=\{s\in\R:e+sv\in\cone\}$. Since $\cone$ is closed and convex and $e\in\inter\cone$, $I$
is a closed interval that contains a neighborhood of $0$. We have $I\ne\R$. Otherwise $s^{-1}(e+sv)\in\cone$ and
$s^{-1}(e-sv)\in\cone$ for all $s>0$, and as $s\to\infty$ closedness gives $v\in\cone$ and $-v\in\cone$, against
pointedness. So $I$ has at least one finite endpoint $s_0\ne0$. The point $e+s_0v$ lies in $\cone$ and is a limit
of points outside $\cone$, so it lies in $\partial\cone$. By \eqref{eq:A-line},
\[
 0=Q(e+s_0v)=Q(e)+s_0^2Q(v),
\]
and $Q(e)>0$, so $Q(v)<0$. Hence $Q$ is negative definite on $H$.

Now put $s_*=\sqrt{Q(e)/(-Q(v))}$. By \eqref{eq:A-line}, $Q(e+sv)<0$ for $|s|>s_*$. Since $Q\ge0$ on $\cone$, the
interval $I$ is contained in $[-s_*,s_*]$. So $I$ has two finite endpoints, one positive and one negative. At each
of them the line passes through a point of $\partial\cone$, where $Q=0$, and the only zeros of $Q$ on the line are
$\pm s_*$. Hence there is no earlier exit, and $I=[-s_*,s_*]$. Equivalently, $e+sv\in\cone$ if and only if
$Q(e+sv)\ge0$. Every element of $H$ has the form $sv$ with $v\neq 0$, so
\begin{equation}\label{eq:A-slice}
 \text{for }v\in H:\qquad e+v\in\cone\iff Q(e)+Q(v)\ge0 .
\end{equation}

Next, $B(e,x)>0$ for every nonzero $x\in\cone$. Indeed $B(e,x)\ge0$ by \eqref{eq:A-B}. If $B(e,x)=0$, then
$0\ne x\in H$ and $Q(x)<0$, which contradicts $Q\ge0$ on $\cone$. So every nonzero $x\in\cone$ can be written as
$x=\lambda(e+v)$ with $\lambda=B(e,x)/B(e,e)>0$ and $v\in H$. Together with \eqref{eq:A-slice} this gives
\[
 \cone\setminus\{0\}=\{\lambda(e+v):\lambda>0,\ v\in H,\ Q(e)+Q(v)\ge0\}.
\]
Put $c=Q(e)$. Since $-Q/c$ is a positive definite quadratic form on $H$, there is a basis of $H$ in which
$-Q(v)/c=|z|^2$, where $z\in\R^{n-1}$ is the coordinate vector of $v$. We write $(t,z)$ for the point
$te+v\in E$. Then $e=(1,0)$ and
\[
 Q(t,z)=c\,(t^2-|z|^2).
\]
A point $(t,z)$ with $t>0$ equals $t(e+v/t)$, and it lies in $\cone$ if and only if $Q(e)+Q(v)/t^2\ge0$, that is,
$t\ge|z|$. No nonzero point with $t\le0$ lies in $\cone$. Since $0\in\cone$, we have shown
\[
 \cone=\{(t,z):t\ge|z|\}.
\]

The elementary records are exactly the null vectors. First let $x=(t,z)$ be null and let $x=y+y'$ with
$y=(t_1,z_1)$ and $y'=(t_2,z_2)$ in $\cone$. Then
\[
 t=|z|\le|z_1|+|z_2|\le t_1+t_2=t .
\]
So all these numbers are equal. Hence $|z_1|=t_1$ and $|z_2|=t_2$, and equality in the triangle inequality shows
that $z_1$ and $z_2$ are nonnegative multiples of $z$. Therefore $y$ and $y'$ are nonnegative multiples of $x$, and
$x$ is elementary. Next let $x=(t,z)$ with $t>|z|$. Choose a unit vector $u\in\R^{n-1}$ with $z=|z|u$; if $z=0$, any
unit vector will do. Then
\begin{equation}\label{eq:A-split}
 x=a+b,\qquad a=\tfrac12(t+|z|)\,(1,u),\quad b=\tfrac12(t-|z|)\,(1,-u),
\end{equation}
with null vectors $a$ and $b$ that are not proportional. So $x$ is not elementary.

For $x\in\inter\cone$ take $a,b$ as in \eqref{eq:A-split}. Since $Q(a)=Q(b)=0$,
\[
 M(x)=M(a+b)=B(a,b)=Q(a+b)-Q(a)-Q(b)=Q(x).
\]
On $\partial\cone$ both $M$ and $Q$ vanish. Hence
\begin{equation}\label{eq:A-MQ}
 M=Q=c\,Q_0\quad\text{on }\cone .
\end{equation}

\emph{Step 3. The dimension.}
For $y=(s,w)\in\R\times\R^{n-1}$ and $x=(t,z)$ we use the pairing $\ip{y}{x}=st+w\cdot z$. Let
\[
 \Omega^*=\{(s,w):s>|w|\}.
\]
This is an open convex cone. For $x=(t,z)\in\cone$ let $|x|=(t^2+|z|^2)^{1/2}$ be the Euclidean norm. Then
$|x|\le\sqrt2\,t$, so for $y=(s,w)\in\Omega^*$
\begin{equation}\label{eq:A-kappa}
 \ip{y}{x}\ge st-|w||z|\ge(s-|w|)\,t\ge\kappa(y)\,|x|,\qquad \kappa(y)=\frac{s-|w|}{\sqrt2}>0 .
\end{equation}
For a positive measure $\mu$ on $\cone$ and for a nonnegative Borel function $f$ on $\cone$ we write
\[
 \Lap\mu(y)=\int_\cone e^{-\ip{y}{x}}\,\dd\mu(x),\qquad
 \Lap(f\mathbf 1_\cone)(y)=\int_\cone f(x)\,e^{-\ip{y}{x}}\,\dd x,\qquad y\in\Omega^*,
\]
where $\dd x=\dd t\,\dd^{n-1}z$. Since $M$ vanishes off $\cone$, \eqref{eq:A-MQ} says that $M=c\,Q_0\mathbf 1_\cone$
on $E$. By \eqref{eq:A-conv}, $M=\nu*\mathbf 1_\cone$.

\emph{Product formula.} Let $y\in\Omega^*$. The function
$(x,u)\mapsto\mathbf 1_\cone(x-u)\,e^{-\ip{y}{x}}$ is nonnegative and Borel, and both $\dd x$ and $\nu$ are
$\sigma$-finite. So Tonelli's theorem applies, without any assumption of finiteness, and the substitution
$x=u+x'$ gives
\begin{align}
 c\,\Lap(Q_0\mathbf 1_\cone)(y)
 &=\int_E M(x)\,e^{-\ip{y}{x}}\,\dd x
  =\int_\cone\Bigl(\int_E\mathbf 1_\cone(x-u)\,e^{-\ip{y}{x}}\,\dd x\Bigr)\dd\nu(u)\notag\\
 &=\int_\cone e^{-\ip{y}{u}}\,\dd\nu(u)\int_\cone e^{-\ip{y}{x'}}\,\dd x'
  =\Lap\nu(y)\;\Lap(\mathbf 1_\cone)(y).\label{eq:A-product}
\end{align}
By \eqref{eq:A-kappa} the integrands of $\Lap(Q_0\mathbf 1_\cone)(y)$ and $\Lap(\mathbf 1_\cone)(y)$ are at most
$|x|^2e^{-\kappa(y)|x|}$ and $e^{-\kappa(y)|x|}$. So both integrals are finite. Both are strictly positive because
the integrands are positive on the nonempty open set $\inter\cone$. Hence $\Lap\nu(y)$ is finite and strictly
positive, and
\begin{equation}\label{eq:A-ratio}
 \Lap\nu(y)=c\,\frac{\Lap(Q_0\mathbf 1_\cone)(y)}{\Lap(\mathbf 1_\cone)(y)}\qquad(y\in\Omega^*).
\end{equation}

\emph{Evaluation of the ratio.} No invariance of $\nu$ is assumed. We use only the symmetry of the two explicit
integrals in \eqref{eq:A-ratio}. Put $A(y)=\Lap(Q_0\mathbf 1_\cone)(y)$ and $D(y)=\Lap(\mathbf 1_\cone)(y)$. For
$\lambda>0$ the substitution $x=\lambda^{-1}x'$ gives
\[
 A(\lambda y)=\lambda^{-n-2}A(y),\qquad D(\lambda y)=\lambda^{-n}D(y),
\]
so $A/D$ is homogeneous of degree $-2$.

Let $L$ be the group of linear maps of $\R\times\R^{n-1}$ generated by the maps $(t,z)\mapsto(t,Rz)$ with $R$
orthogonal and by the boosts
\[
 (t,z_1,z_2,\dots,z_{n-1})\mapsto
 (t\cosh\beta+z_1\sinh\beta,\ t\sinh\beta+z_1\cosh\beta,\ z_2,\dots,z_{n-1}),\qquad\beta\in\R .
\]
Each generator $g$ satisfies $Q_0\circ g=Q_0$ and $|\det g|=1$. It also satisfies $g\cone=\cone$: for $(t,z)\in\cone$
the first coordinate of $g(t,z)$ is nonnegative, because $|z_1\sinh\beta|\le t\cosh\beta$, and $Q_0\ge0$ is preserved,
so $g\cone\subset\cone$. The inverse of a generator is a generator, so also $g^{-1}\cone\subset\cone$. The transpose
$g^{\mathsf T}$ of a generator is again a generator. So all these properties hold for every $g\in L$, and $L$ is closed
under transposition. Since $\Omega^*=\inter\cone$ in these coordinates, every $g\in L$ maps $\Omega^*$ onto itself.

Let $g\in L$. Then $\ip{g^{\mathsf T}y}{x}=\ip{y}{gx}$, and the substitution $x'=gx$ gives
\[
 A(g^{\mathsf T}y)=\int_\cone Q_0(x)\,e^{-\ip{y}{gx}}\,\dd x=\int_\cone Q_0(x')\,e^{-\ip{y}{x'}}\,\dd x'=A(y),
\]
and in the same way $D(g^{\mathsf T}y)=D(y)$. So $A$ and $D$ are invariant under $L$. Let $y=(s,w)\in\Omega^*$ and
$\lambda=(s^2-|w|^2)^{1/2}$. A rotation takes $y$ to $(s,|w|,0,\dots,0)$, and the boost with $\tanh\beta=-|w|/s$
takes this point to $(\lambda,0)$. In short,
\begin{equation}\label{eq:A-trans}
 \text{for every }y\in\Omega^*\text{ there is }g\in L\text{ with }gy=(Q_0(y)^{1/2},0).
\end{equation}
Hence
\[
 \frac{A(y)}{D(y)}=\frac{A(\lambda,0)}{D(\lambda,0)}=\lambda^{-2}\,\frac{A(1,0)}{D(1,0)} .
\]
With $K=c\,A(1,0)/D(1,0)>0$ we obtain
\begin{equation}\label{eq:A-K}
 \Lap\nu(s,w)=\frac{K}{s^2-|w|^2}\qquad(s>|w|).
\end{equation}

\emph{Differentiation under the integral sign.} Let $y_0\in\Omega^*$ and $\kappa=\kappa(y_0)$. Let
$|y-y_0|\le\kappa/4$. By \eqref{eq:A-kappa}, for $x\in\cone$,
\[
 \ip{y}{x}\ge\ip{y_0}{x}-\tfrac\kappa4|x|\ge\tfrac34\ip{y_0}{x}
 \ge\tfrac12\ip{y_0}{x}+\tfrac\kappa4|x| .
\]
Every partial derivative of $e^{-\ip{y}{x}}$ in $y$ of order $j\le2$ is $e^{-\ip{y}{x}}$ times a product of $j$
coordinates of $x$, up to sign. So its absolute value is at most
\[
 |x|^{j}e^{-\kappa|x|/4}\,e^{-\ip{y_0/2}{x}}\le C\,e^{-\ip{y_0/2}{x}},
\]
with a constant $C$ that does not depend on $x$ or $y$. Since $y_0/2\in\Omega^*$, the right side is integrable with
respect to $\nu$. By dominated convergence $\Lap\nu$ has continuous second derivatives near $y_0$, and they may be
computed under the integral sign. Therefore
\[
 (\partial_s^2-\Delta_w)\Lap\nu(y)=\int_\cone(t^2-|z|^2)\,e^{-\ip{y}{x}}\,\dd\nu(x)=0
 \qquad(y\in\Omega^*),
\]
because $\nu$ is concentrated on elementary records and these satisfy $t^2=|z|^2$.

\emph{Conclusion.} Now differentiate \eqref{eq:A-K} at $y=(1,0)$. In the direction $s$ we have
$\partial_s^2(Ks^{-2})=6Ks^{-4}$, which is $6K$ at $s=1$. In the direction $w_j$ we have
$K/(1-w_j^2)=K(1+w_j^2+\cdots)$, whose second derivative at $w_j=0$ is $2K$. There are $n-1$ directions $w_j$. Hence
\[
 0=(\partial_s^2-\Delta_w)\Lap\nu(1,0)=6K-2(n-1)K ,
\]
and since $K>0$ we get $n-1=3$, that is, $n=4$.

Steps 1 and 2 do not exclude the case $n=2$. It is excluded here. It can also be excluded directly: for $n=2$ the
cone has exactly two extreme rays, each of them is a proper face, and $\nu$ is concentrated on their union. So
$\nu=0$ by Lemma~\ref{lem:basic}(d), against the assumption $\nu\ne0$.

\emph{Uniqueness.} The cone being the Lorentz cone, the measure $\nu$ is determined by its count $M=c\,Q_0$. Indeed
\eqref{eq:A-product} holds for every positive Radon measure on $\cone$ with this count, so $\Lap\nu$ is determined
on $\Omega^*$ by \eqref{eq:A-ratio}. Fix $y_0\in\Omega^*$ and let $\mu=e^{-\ip{y_0}{\cdot}}\nu$. This is a finite
measure, and
\[
 \int e^{-\ip{h}{x}}\,\dd\mu(x)=\Lap\nu(y_0+h)
\]
is finite for all $h$ in an open ball $U$ around $0$. A finite measure whose moment generating function is finite near
$0$ is determined by that function near $0$. To see this, put
$F(\zeta)=\int e^{-\ip{\zeta}{x}}\,\dd\mu(x)$ for complex $\zeta=h+\mathrm i\eta$ with $h\in U$ and $\eta\in\R^n$. The
integrand has absolute value $e^{-\ip{h}{x}}$, so the integral converges. For a coordinate $x_j$ and $\varepsilon>0$ we
have $|x_j|\le\varepsilon^{-1}(e^{\varepsilon x_j}+e^{-\varepsilon x_j})$, so $|x_j|e^{-\ip{h}{x}}$ is bounded by
$\varepsilon^{-1}$ times the sum of the two integrands at the real points $h\pm\varepsilon e_j$, which lie in $U$ when
$\varepsilon$ is small. The bound is locally uniform: if $h'$ differs from $h$ by at most $\varepsilon$ in the $j$-th coordinate, then
$|x_j|e^{-\ip{h'}{x}}\le\varepsilon^{-1}e^{2\varepsilon|x_j|}e^{-\ip{h}{x}}$, which is at most $\varepsilon^{-1}$ times
the sum of the integrands at $h\pm2\varepsilon e_j$. Hence one may differentiate under the integral, and $F$ is
complex differentiable in each variable. It is also continuous. Indeed, if $|\operatorname{Re}\zeta'_i-h_i|\le\delta$
for all $i$, then
$|e^{-\ip{\zeta'}{x}}|\le e^{-\ip{h}{x}}\prod_i(e^{\delta x_i}+e^{-\delta x_i})=\sum_{\sigma\in\{\pm1\}^n}e^{-\ip{h-\delta\sigma}{x}}$,
and the right side is $\mu$-integrable when $\delta$ is so small that the $2^n$ points $h-\delta\sigma$ lie in $U$;
so dominated convergence applies. By Osgood's lemma $F$ is holomorphic on the connected open set
$U+\mathrm i\R^n$. The derivatives of $F$ at $0$ are the derivatives of the real function $h\mapsto F(h)$ at $0$, so by
the identity theorem $F$ is determined on $U+\mathrm i\R^n$ by its values on $U$. In particular
$\eta\mapsto F(\mathrm i\eta)$, the Fourier transform of $\mu$, is determined, and a finite measure is determined by its
Fourier transform. So $\mu$ is determined, and with it $\nu=e^{\ip{y_0}{\cdot}}\mu$.

\emph{Step 4. Existence and constants.}
Let $n=4$, let $\cone=\{(t,z):t\ge|z|\}\subset\R\times\R^3$ and let $\nu_0$ be the measure \eqref{eq:A-nu0}. It is a
nonzero positive Radon measure. It is concentrated on the null vectors, which are the elementary records of $\cone$
by Step 2; the origin has measure zero. Let $M_0$ be its completion count.

The measure $\nu_0$ is invariant under $L$. To see this, let $f$ be continuous with compact support. For
$\varepsilon>0$ put
\[
 J_\varepsilon(f)=\frac1\varepsilon\int_{\{t>0,\ 0<Q_0(t,z)<\varepsilon\}}f(t,z)\,\dd t\,\dd^3z
 =\int_{\R^3}\Bigl(\frac1\varepsilon\int_{|z|}^{(|z|^2+\varepsilon)^{1/2}}f(t,z)\,\dd t\Bigr)\dd^3z .
\]
The inner interval has length $\varepsilon/\bigl((|z|^2+\varepsilon)^{1/2}+|z|\bigr)$. This is at most
$\varepsilon/(2|z|)$, and divided by $\varepsilon$ it tends to $1/(2|z|)$. So the inner expression is bounded by
$\sup|f|/(2|z|)$, it vanishes for $z$ outside a fixed bounded set, and it tends to $f(|z|,z)/(2|z|)$ as
$\varepsilon\to0$. By dominated convergence $J_\varepsilon(f)\to\int f\,\dd\nu_0$. Each $g\in L$ preserves Lebesgue
measure, $Q_0$, and the set $\{t>0,\ Q_0>0\}=\inter\cone$. Hence $J_\varepsilon(f\circ g)=J_\varepsilon(f)$, and in
the limit $\int f\circ g\,\dd\nu_0=\int f\,\dd\nu_0$. Two Radon measures that give the same integral to every continuous
function with compact support are equal. So the image of $\nu_0$ under $g$ is $\nu_0$, that is,
$\nu_0(gA)=\nu_0(A)$ for every Borel set $A$ and every $g\in L$.

Let $T>0$. A null vector $(|z|,z)$ lies below $(T,0)$ if and only if $T-|z|\ge|z|$, that is, $|z|\le T/2$. So
\[
 M_0(T,0)=\int_{|z|\le T/2}\frac{\dd^3z}{2|z|}=\int_0^{T/2}\frac{4\pi r^2}{2r}\,\dd r
 =\int_0^{T/2}2\pi r\,\dd r=\frac{\pi T^2}{4}.
\]
For $x\in\inter\cone$ choose $g\in L$ with $gx=(Q_0(x)^{1/2},0)$, which is possible by \eqref{eq:A-trans}. Since $g$
is linear and $g\cone=\cone$, it maps $[0,x]$ onto $[0,gx]$. By invariance
$M_0(x)=M_0(gx)=\tfrac\pi4Q_0(x)$. Let now $x\in\partial\cone$. Then $x=0$ or $x$ is null, hence elementary, and
$[0,x]=\{sx:0\le s\le1\}$. This set projects to a segment in $\R^3$, which is a Lebesgue null set, so
$M_0(x)=0=\tfrac\pi4Q_0(x)$. Thus $M_0=\tfrac\pi4Q_0$ on $\cone$, and the measure
\[
 \frac{4c}{\pi}\,\nu_0\quad\text{has the count}\quad \frac{4c}{\pi}\cdot\frac{\pi}{4}\,Q_0=c\,Q_0 .
\]
By the uniqueness shown in Step 3, the measure $\nu$ of the theorem is $\frac{4c}{\pi}\nu_0$.

For the converse let $c>0$ and $\nu=\frac{4c}\pi\nu_0$, so that $M=c\,Q_0$ on $\cone$. We verify \Aone{2}. Let
$a,b$ be null and suppose that $a+b\in\partial\cone$. Then $a+b$ is null, hence elementary, and so $a$ and $b$ are
multiples of $a+b$ and are proportional. For fixed $a$ the null vectors proportional to $a$ form a ray, which has
$\nu$-measure zero because it projects to a ray in $\R^3$. By Fubini's theorem $a+b\in\inter\cone$ for
$\nu\otimes\nu$-almost every $(a,b)$. We verify \Atwo{2}. For null $a,b$ we have $\eta(a,a)=\eta(b,b)=0$, so
\begin{equation}\label{eq:A-eta}
 M(a+b)=c\,\eta(a+b,a+b)=2c\,\eta(a,b).
\end{equation}
If $x=\sum_ia_i$ is an elementary decomposition, then $\sum_iM(a_i+b)=2c\,\eta(x,b)$, which depends only on $x$ and
$b$. This is \Atwo{2}, and the form of Lemma~\ref{lem:basic}(a) is $B=2c\,\eta$.

Finally, \eqref{eq:A-nu0} says that $\nu_0=\delta(t-|z|)/(2|z|)$. The retarded fundamental solution of
$\partial_t^2-\Delta_z$ in $\R\times\R^3$ is $G_{\rm ret}=\delta(t-|z|)/(4\pi|z|)$ \cite{Hor}. So
$\nu_0=2\pi\,G_{\rm ret}$ and
\[
 \nu=\frac{4c}{\pi}\cdot2\pi\,G_{\rm ret}=8c\,G_{\rm ret}.\qedhere
\]
\end{proof}

\begin{proposition}[Counts are qubit probabilities]\label{prop:qubit}
In the situation of Theorem~\ref{thm:two} let $U=(1,0)$ and let $U=b_++b_-$ be a decomposition into two elementary
records, so $b_\pm=\tfrac12(1,\mp w)$ with $w\in\R^3$, $|w|=1$. For a record $x=(1,r)$, $|r|\le1$,
\[
 \frac{B(x,b_\pm)}{B(x,U)}=\frac{1\pm r\cdot w}{2}.
\]
Let $\sigma=(\sigma_1,\sigma_2,\sigma_3)$ be the Pauli matrices. Under $x\mapsto\rho=\tfrac12(I+r\cdot\sigma)$ this
ratio is $\tr(\rho P_\pm)$ with $P_\pm=\tfrac12(I\pm w\cdot\sigma)$.
\end{proposition}

\begin{proof}
Let $U=(t_1,z_1)+(t_2,z_2)$ with null vectors $(t_1,z_1)$ and $(t_2,z_2)$. Then $z_2=-z_1$, so
$t_1=|z_1|=|z_2|=t_2$, and $t_1+t_2=1$ gives $t_1=t_2=\tfrac12$. This is the stated form with $w=-2z_1$. By
\eqref{eq:A-eta} and bilinearity $B=2c\,\eta$. Hence
\[
 B(x,b_\pm)=2c\cdot\tfrac12\bigl(1-r\cdot(\mp w)\bigr)=c\,(1\pm r\cdot w),\qquad B(x,U)=2c,
\]
and the quotient is $(1\pm r\cdot w)/2$. On the other side, $\tr I=2$, $\tr\sigma_i=0$ and
$\tr(\sigma_i\sigma_j)=2\delta_{ij}$, so
\[
 \tr(\rho P_\pm)=\tfrac14\bigl(\tr I\pm\tr((r\cdot\sigma)(w\cdot\sigma))\bigr)=\tfrac14(2\pm2\,r\cdot w)
 =\tfrac12(1\pm r\cdot w).\qedhere
\]
\end{proof}

The map $(1,r)\mapsto\tfrac12(I+r\cdot\sigma)$ sends the normalized record $2b_\mp=(1,\pm w)$ to $P_\pm$. So $P_\pm$
corresponds to $b_\mp$: the count of $x$ against the probe $b_+$, divided by $B(x,U)$, is the Born probability of the
complementary part $b_-$, and vice versa. The reading of a ratio of counts as a probability is an interpretation, not
a theorem.

\begin{remark}[The hypotheses are needed]\label{rem:sharp}
The following four examples show what happens when one hypothesis of Theorem~\ref{thm:two} is dropped.

\emph{Example 1: \Atwo{2} without \Aone{2}.} Let $\cone_1$ be the Lorentz cone in $\R^4$ and let $\nu_1$ be the
measure of Theorem~\ref{thm:two} for a constant $c>0$. Let $E=\R^4\times\R^4$, $\cone=\cone_1\times\cone_1$, and let
$\nu$ be the sum of the copy of $\nu_1$ on $\cone_1\times\{0\}$ and the copy of $\nu_1$ on $\{0\}\times\cone_1$. Since
$(x',x'')=(x',0)+(0,x'')$, the elementary records of $\cone$ are the vectors $(a,0)$ and $(0,a)$ with $a$ elementary
in $\cone_1$, and $\nu$ is concentrated on them. An interval in $\cone$ is the product of the intervals in the two
factors. So
\[
 M(x',x'')=\nu_1([0,x'])+\nu_1([0,x''])=c\,Q_0(x')+c\,Q_0(x'')\qquad(x',x''\in\cone_1).
\]
For null $a,b$ in $\R^4$ we get $M((a,0)+(b,0))=2c\,\eta(a,b)$ and $M((0,a)+(0,b))=2c\,\eta(a,b)$ from
\eqref{eq:A-eta}, and $M((a,0)+(0,b))=c\,Q_0(a)+c\,Q_0(b)=0$. So for all elementary records $a,b$ of $\cone$ the
number $M(a+b)$ is the value $B(a,b)$ of the bilinear form
\[
 B\bigl((x',x''),(y',y'')\bigr)=2c\,\eta(x',y')+2c\,\eta(x'',y'').
\]
Hence \Atwo{2} holds. The pairs of records that both lie in $\cone_1\times\{0\}$ have positive
$\nu\otimes\nu$-measure, and their sums lie in $\cone_1\times\{0\}\subset\partial\cone$. So \Aone{2} fails. The
dimension is $8$.

\emph{Example 2: \Aone{2} without \Atwo{2}.} Let $n\ge3$, let $\cone=\{(t,z):t\ge|z|\}\subset\R\times\R^{n-1}$, and let
$\nu$ be given by $\int f\,\dd\nu=\int_{\R^{n-1}}f(|z|,z)\,\dd^{n-1}z/(2|z|)$. The density $1/(2|z|)$ is locally
integrable on $\R^{n-1}$ because $n-1\ge2$, so $\nu$ is a Radon measure, and it is concentrated on the null vectors.
A ray of null vectors projects to a ray in $\R^{n-1}$ and has measure zero. So \Aone{2} holds by the argument of
Step 4. Hence \Aone{2} alone allows every $n\ge3$. By Theorem~\ref{thm:two}, \Atwo{2} fails for $n\ne4$.

\emph{Example 3: $\nu$ not concentrated on elementary records, $n=2$.} Let $\cone=[0,\infty)^2\subset\R^2$ and let
$\nu$ be Lebesgue measure on $\cone$. For $x=(x_1,x_2)\in\cone$ the interval $[0,x]$ is the rectangle
$[0,x_1]\times[0,x_2]$, so $M(x)=x_1x_2$. Let $e_1=(1,0)$ and $e_2=(0,1)$. The elementary records are $se_1$ and
$se_2$ with $s>0$. For the probe $b=\beta e_1$ with $\beta>0$ we have
\[
 M(se_1+\beta e_1)=0,\qquad M(se_2+\beta e_1)=\beta s .
\]
So if $x=\sum_ia_i$ is an elementary decomposition, then $\sum_iM(a_i+b)$ is $\beta$ times the sum of the second
coordinates of the $a_i$, that is, $\beta x_2$. This depends only on $x$ and $b$. In the same way the probe
$\beta e_2$ gives $\beta x_1$. So \Atwo{2} holds. Almost every pair of points of $\cone$ has positive coordinates and
hence an interior sum, so \Aone{2} holds. But $n=2$.

\emph{Example 4: $\nu$ not concentrated on elementary records, $n=3$.} Let
$\cone=\{(t,z):t\ge|z|\}\subset\R\times\R^2$ and let
\[
 \nu=Q_0^{-1/2}\,\mathbf 1_{\inter\cone}\,\dd t\,\dd^2z .
\]
This is a Radon measure. Indeed a bounded subset of $\cone$ is contained in $\{|z|\le t\le R\}$ for some $R>0$, and in
polar coordinates
\[
 \nu\bigl(\{|z|<t\le R\}\bigr)=\int_0^R\Bigl(\int_0^t\frac{2\pi r\,\dd r}{(t^2-r^2)^{1/2}}\Bigr)\dd t
 =\int_0^R2\pi t\,\dd t=\pi R^2<\infty .
\]
We claim that $M=\tfrac\pi3Q_0$ on $\cone$. First let $x=(T,0)$ with $T>0$. The interval $[0,x]$ consists of the points
$(t,z)$ with $0\le t\le T$ and $|z|\le\min(t,T-t)$. For $0\le\rho\le t$,
\[
 \int_0^\rho\frac{2\pi r\,\dd r}{(t^2-r^2)^{1/2}}=2\pi\bigl(t-(t^2-\rho^2)^{1/2}\bigr).
\]
We take $\rho=t$ for $t\le T/2$ and $\rho=T-t$ for $t\ge T/2$. In the second case $t^2-\rho^2=2Tt-T^2$. Hence
\[
 M(T,0)=\int_0^T2\pi t\,\dd t-2\pi\int_{T/2}^T(2Tt-T^2)^{1/2}\,\dd t
 =\pi T^2-2\pi\,\frac{(T^2)^{3/2}}{3T}=\frac{\pi T^2}{3}.
\]
The maps in the group $L$ of Step 3, for $n=3$, preserve Lebesgue measure, $Q_0$ and $\cone$. So they preserve $\nu$,
and as in Step 4 they give $M(x)=\tfrac\pi3Q_0(x)$ for all $x\in\inter\cone$. For $x\in\partial\cone$ the interval
$[0,x]$ is contained in $\partial\cone$, by (P1), (P3) and a supporting functional, so $M(x)=0=\tfrac\pi3Q_0(x)$. This proves
the claim. The elementary records are the null vectors, and for null $a,b$ we get
$M(a+b)=\tfrac{2\pi}3\,\eta(a,b)$, which is linear in $a$. So \Atwo{2} holds as in Step 4. Also \Aone{2} holds,
because $\nu$-almost every point lies in $\inter\cone$ and a sum of two interior points is interior. But $n=3$.
\end{remark}

\begin{corollary}[Without \Aone{2}]\label{cor:faces}
Assume only \Atwo{2} and that $B\ne0$. Call a face $F$ of $\cone$ \emph{active} if $B(a,b)>0$ for some elementary
$a,b\in F$. Then every inclusion-minimal active face is linearly isomorphic to the four-dimensional Lorentz cone, with
the restriction of $\nu$ a positive multiple of $\nu_0$. In particular $n\ge4$.
\end{corollary}

\begin{proof}
\emph{Minimal active faces exist.} The elementary records span $E$ and $B\ne0$, so $B(a,b)\ne0$ for some elementary
$a,b$. Since $B(a,b)=M(a+b)\ge0$, we have $B(a,b)>0$. So $\cone$ itself is an active face. By (P2) a face is determined
by its span, so a face that is strictly contained in another one has strictly smaller dimension. Hence an active face
of least dimension is an inclusion-minimal active face.

\emph{Restriction to a face.} Let $F$ be a face of $\cone$ and let $E_F=\operatorname{span}F$. By (P2), $F$ is closed.
It is a pointed convex cone, and it is generating in $E_F$. Let $x\in F$. If $x=y+z$ with $y,z\in\cone$, then
$y,z\in F$. This has three consequences. First, all parts of an elementary decomposition of $x$ lie in $F$. Second, a
record in $F$ is elementary in $F$ if and only if it is elementary in $\cone$. Third, $[0,x]\subset F$, and $[0,x]$ is
also the interval below $x$ formed in the cone $F$. Let $\nu_F$ be the restriction of $\nu$ to $F$. It is a positive
Radon measure on $E_F$, concentrated on the elementary records of $F$, and its completion count is the restriction of
$M$ to $F$. Since \Atwo{2} holds for $(\cone,\nu)$, it holds for $(F,\nu_F)$. The proof of
Lemma~\ref{lem:basic}(a) uses neither $\nu\ne0$ nor $\dim E\ge2$, so it applies to $(F,\nu_F)$ also when $\nu_F=0$ or
$\dim E_F=1$. By the uniqueness in that lemma the form of $(F,\nu_F)$ is the restriction of $B$ to $E_F\times E_F$.

Now let $F$ be an inclusion-minimal active face, and let $a,b\in F$ be elementary with $B(a,b)>0$. Then
$\nu_F([0,a+b])=M(a+b)>0$, so $\nu_F\ne0$.

\emph{The dimension of $F$ is at least $3$.} By Lemma~\ref{lem:basic}(b) extreme rays have $\nu$-measure zero. Also
$B(a',a')=M(2a')=0$ for every elementary $a'$, because $2a'$ is one elementary record. If $\dim F=1$, then $F$ is a
ray, any two of its elementary records are proportional, and $B$ vanishes on them. So $F$ is not active. If
$\dim F=2$, then $F$ is a closed pointed planar cone with exactly two extreme rays. The measure $\nu_F$ is concentrated
on their union, and each has measure zero. So $\nu_F=0$, which was excluded.

\emph{Positivity.} Let $x$ lie in the relative interior of $F$, that is, in the interior of $F$ as a subset of $E_F$.
Then $r=x-\varepsilon(a+b)\in F$ for some $\varepsilon>0$. As in Step 1 of the proof of Theorem~\ref{thm:two}, $B\ge0$
on $F\times F$ gives
\[
 B(x,x)\ge\varepsilon^2B(a+b,a+b)\ge2\varepsilon^2B(a,b)>0 .
\]

\emph{Vanishing.} Let $y\in F$ lie on the relative boundary of $F$. There is a linear functional $\ell'\ne0$ on $E_F$
with $\ell'\ge0$ on $F$ and $\ell'(y)=0$. By (P1), applied to the cone $F$ in $E_F$, the set $F'=F\cap\ker\ell'$ is a
proper face of $F$. It is also a face of $\cone$: if $u,v\in\cone$ and $u+v\in F'$, then $u,v\in F$ because $F$ is a
face of $\cone$, and then $u,v\in F'$ because $F'$ is a face of $F$. Since $F$ is minimal, $F'$ is not active. So
$B(a',b')=0$ for all elementary $a',b'\in F'$. Let $y=\sum_ia_i$ be an elementary decomposition. All $a_i$ lie in $F'$,
and hence $B(y,y)=\sum_{i,j}B(a_i,a_j)=0$.

\emph{Shape.} Step 2 of the proof of Theorem~\ref{thm:two}, up to and including the description of the elementary
records, uses only that $\cone$ is a closed, pointed, generating convex cone in a space of dimension at least $2$, that
$B\ge0$ on $\cone\times\cone$, and \eqref{eq:A-sign}. All this holds for $F$ in $E_F$ with the restriction of $B$. So in
suitable linear coordinates $(t,z)$ on $E_F$, with some $c>0$, we have $F=\{t\ge|z|\}$ and $\tfrac12B(x,x)=c\,Q_0(x)$,
and the elementary records of $F$ are the null vectors. For $x$ in the relative interior of $F$, \eqref{eq:A-split}
gives $M(x)=c\,Q_0(x)$ as in Step 2. Let $x$ be on the relative boundary of $F$. Then $x$ is $0$ or a null vector, so it
is a sum of at most one elementary record, and $M(x)=0=c\,Q_0(x)$ by Lemma~\ref{lem:basic}(b). This replaces the use of
\Aone{2}. So $M=c\,Q_0$ on $F$.

\emph{Dimension and measure.} Apart from the direct exclusion of $n=2$, which is not needed, Step 3 uses only that the
cone is $\{t\ge|z|\}$, that the measure is a positive Radon measure concentrated on null vectors, and that its count is
$c\,Q_0$ with $c>0$. All this holds for $(F,\nu_F)$. So $\dim F=4$. By the uniqueness in Step 3 and the count of $\nu_0$
in Step 4, $\nu_F=\frac{4c}{\pi}\nu_0$. Finally $n\ge\dim F=4$.
\end{proof}
\section{Every size: complex quantum theory obeys the rule}\label{sec:complex}

Fix an integer $k\ge2$. Let $E_k=\Herm_k(\C)$ be the real vector space of Hermitian $k\times k$ matrices. Its real
dimension is $k^2$. Let $\cone_k\subset E_k$ be the set of positive semidefinite matrices. It is a closed convex
cone. It is pointed, because a Hermitian matrix $X$ with $v^*Xv=0$ for all $v\in\C^k$ is zero. It is generating,
because every Hermitian matrix is a difference of two positive semidefinite matrices, by the spectral theorem. Its
interior is the set of positive definite matrices. As in Section~\ref{sec:setting}, $X\pre Y$ means that $Y-X$ is
positive semidefinite. Vectors in $\C^k$ are columns, $\ip{x}{y}=x^*y$ is the standard inner product, linear in the
second argument, and $|x|^2=\ip{x}{x}$. Put
\[
 q:\C^k\to\cone_k,\qquad q(v)=vv^* .
\]

The elementary records of $\cone_k$ are exactly the matrices $q(v)$ with $v\ne0$ (see also \cite{Bar}). To see this,
let $v\ne0$ and $vv^*=Y+Z$ with $Y,Z\in\cone_k$. If $u\perp v$, then $u^*Yu+u^*Zu=|u^*v|^2=0$, so $u^*Yu=0$, and hence
$Yu=0$ because $Y$ is positive semidefinite. So $Y$ vanishes on $v^\perp$. Since $Y$ is Hermitian, its range is
orthogonal to $v^\perp$, so it lies in $\C v$. Therefore $Y=\lambda vv^*$ with $\lambda\ge0$, and the same holds for
$Z$. Conversely, let $X\in\cone_k$ have rank at least two. The spectral theorem gives $X=\sum_j\lambda_ju_ju_j^*$ with
orthonormal $u_j$ and at least two positive $\lambda_j$, say $\lambda_1,\lambda_2>0$. Then
$X=\lambda_1u_1u_1^*+(X-\lambda_1u_1u_1^*)$ is a sum of two elements of $\cone_k$, and the first is not a multiple of
$X$. So $X$ is not elementary.

Let $\nu_k$ be the image under $q$ of Lebesgue measure on $\C^k=\R^{2k}$, that is,
\[
 \nu_k(A)=\vol\{v\in\C^k:q(v)\in A\}\qquad(A\subset E_k\text{ Borel}).
\]
Since $\tr q(v)=|v|^2$, the preimage of a bounded set is bounded. So $\nu_k$ is finite on compact sets, and it is a
nonzero positive Radon measure. It is concentrated on elementary records, because the only $v$ for which $q(v)$ is not
elementary is $v=0$.

In quantum language, $\cone_k$ is the cone of unnormalized states of a $k$-level system, and the elementary records are
the unnormalized pure states.

\begin{theorem}\label{thm:complex}
For every $k\ge2$ the pair $(\cone_k,\nu_k)$ satisfies \Aone{k} and \Atwo{k}. Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M(X)=\dfrac{\pi^k}{k!}\det X$ for $X\in\cone_k$.
\item For $v_1,\dots,v_k\in\C^k$, with $V=[v_1\ \cdots\ v_k]$,
\[
 M\bigl(q(v_1)+\dots+q(v_k)\bigr)=\frac{\pi^k}{k!}\,|\det V|^2 .
\]
The form of Lemma~\ref{lem:basic} is $T=\pi^kD$, where $D$ is the symmetric $k$-linear form on $E_k$ with
$D(X,\dots,X)=\det X$ (the mixed discriminant).
\item \textup{(Born rule.)} Let $e_1,\dots,e_k$ be an orthonormal basis of $\C^k$ and let $X\in\cone_k$, $X\ne0$, with
any elementary decomposition $X=\sum_ja_j$. Test $X$ against the probe made of all frame records except the $i$-th:
\[
 N_i(X)=\sum_jM\Bigl(a_j+\sum_{l\ne i}q(e_l)\Bigr)=\frac{\pi^k}{k!}\,\ip{e_i}{Xe_i},\qquad
 \frac{N_i(X)}{\sum_lN_l(X)}=\frac{\ip{e_i}{Xe_i}}{\tr X}.
\]
So the count fractions are the probabilities that quantum theory assigns to the outcomes $e_1,\dots,e_k$ in the state
$X/\tr X$. More generally, for linearly independent $w_2,\dots,w_k$ with Gram determinant $G$ and a unit vector $u$
orthogonal to all of them,
\[
 \sum_jM\bigl(a_j+q(w_2)+\dots+q(w_k)\bigr)=\frac{\pi^k}{k!}\,G\,\ip{u}{Xu}.
\]
\item \textup{(Impulse.)} Let $\det(\partial_X)$ be the constant-coefficient differential operator of order $k$ on
$E_k$ with $\det(\partial_X)e^{\tr(XY)}=\det(Y)e^{\tr(XY)}$ for $Y\in E_k$. Then
\[
 \det(\partial_X)\nu_k=\pi^k\delta_0 .
\]
For $k=2$, in the coordinates
\begin{equation}\label{eq:B-coords}
 X=\begin{pmatrix}t+z_1&z_2+\mathrm iz_3\\ z_2-\mathrm iz_3&t-z_1\end{pmatrix},
\end{equation}
one has $\det(\partial_X)=\tfrac14(\partial_t^2-\Delta_z)$, and this is the statement about the retarded solution in
Theorem~\ref{thm:two} with $c=\pi^2/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Proof of \textup{(i)}.} By definition $M(X)=\vol\{v\in\C^k:q(v)\pre X\}$.

Let first $X$ be positive definite, and let $X^{1/2}$ be its positive definite square root. For an invertible matrix
$A$ one has $Y\pre Z$ if and only if $AYA^*\pre AZA^*$. With $A=X^{-1/2}$ we get
\[
 vv^*\pre X\iff ww^*\pre I,\qquad w=X^{-1/2}v .
\]
The matrix $ww^*$ has the eigenvalue $|w|^2$, and its other eigenvalues are zero. So $ww^*\pre I$ if and only if
$|w|\le1$. Hence $\{v:q(v)\pre X\}=X^{1/2}(\bar B)$, where $\bar B$ is the closed unit ball of $\C^k$.

Two standard facts give its volume. First, a complex-linear map $A$ of $\C^k$ has determinant $|\det A|^2$ as a
real-linear map of $\R^{2k}$. Indeed $A$ is unitarily similar to an upper triangular matrix with diagonal entries
$\alpha_1,\dots,\alpha_k$. The real matrix of that triangular map is block triangular, and its diagonal blocks are the
maps $z\mapsto\alpha_jz$ of $\C=\R^2$, with real determinant $|\alpha_j|^2$. Second, $\vol(\bar B)=\pi^k/k!$, which is
the formula $\pi^{m/2}/\Gamma(\tfrac m2+1)$ for the volume of the unit ball of $\R^m$ at $m=2k$. Therefore
\[
 M(X)=|\det X^{1/2}|^2\vol(\bar B)=\frac{\pi^k}{k!}\det X .
\]

Let now $X\in\cone_k$ be singular, and let $q(v)\pre X$. For $u\in\ker X$ we get $0\le u^*(X-vv^*)u=-|u^*v|^2$, so
$v\perp u$. Thus $v\in(\ker X)^\perp=\range X$. This is a proper complex subspace of $\C^k$, so it has Lebesgue measure
zero. Hence $M(X)=0=\det X$.

\emph{Proof of \Aone{k}.} The function $|\det[v_1\ \cdots\ v_k]|^2$ is a nonzero real polynomial on $(\C^k)^k$, so its
zero set has Lebesgue measure zero. Hence almost every $k$-tuple of vectors is a basis of $\C^k$. In that case
$\sum_iq(v_i)=VV^*$ is positive definite, because $u^*VV^*u=|V^*u|^2>0$ for $u\ne0$. So the sum lies in
$\inter\cone_k$. Since $\nu_k$ is the image of Lebesgue measure under $q$, this is \Aone{k}.

\emph{The formula in \textup{(ii)}.} We have $\sum_iq(v_i)=VV^*$ and $\det(VV^*)=\det V\,\overline{\det V}=|\det V|^2$.
Now use (i).

\emph{Proof of \Atwo{k}.} Fix elementary records $b_i=q(w_i)$, $i=2,\dots,k$. Expansion along the first column shows
that $v\mapsto\det[v,w_2,\dots,w_k]$ is a complex-linear function of $v$. So there is a vector $h\in\C^k$, depending
only on $w_2,\dots,w_k$, with $\det[v,w_2,\dots,w_k]=h^*v$. For every elementary $a=q(v)$ the formula in (ii) gives
\begin{equation}\label{eq:B-linear}
 M(a+b_2+\dots+b_k)=\frac{\pi^k}{k!}\,|h^*v|^2=\frac{\pi^k}{k!}\,h^*vv^*h=\frac{\pi^k}{k!}\tr(hh^*a).
\end{equation}
The right side is the value at $a$ of a real-linear functional on $E_k$. Hence if $\sum_ia_i=\sum_ja'_j$ with all
$a_i,a'_j$ elementary, the sums of the corresponding counts agree. This is \Atwo{k}.

\emph{The form in \textup{(ii)}.} The determinant is a homogeneous polynomial of degree $k$ on $E_k$ with real values.
Hence there is a unique symmetric $k$-linear form $D$ on $E_k$ with $D(X,\dots,X)=\det X$. Expanding
$D(\sum_it_iX_i,\dots,\sum_it_iX_i)$ shows that the coefficient of $t_1\cdots t_k$ in $\det(\sum_it_iX_i)$ is
$k!\,D(X_1,\dots,X_k)$. For $X_i=q(v_i)$ and real $t_1,\dots,t_k$,
\[
 \det\Bigl(\sum_it_iq(v_i)\Bigr)=\det\bigl(V\operatorname{diag}(t_1,\dots,t_k)V^*\bigr)=t_1\cdots t_k\,|\det V|^2 .
\]
So $D(q(v_1),\dots,q(v_k))=|\det V|^2/k!$, and therefore
$\pi^kD(q(v_1),\dots,q(v_k))=M(q(v_1)+\dots+q(v_k))$. Since \Atwo{k} holds, Lemma~\ref{lem:basic}(a) applies, and its
uniqueness statement gives $T=\pi^kD$.

\emph{Proof of \textup{(iii)}.} Let $v\in\C^k$. Let $V_i$ be the matrix with columns $e_1,\dots,e_k$, except that
$e_i$ is replaced by $v$. Let $U=[e_1\ \cdots\ e_k]$, a unitary matrix. Then $U^*V_i$ is the identity matrix with its
$i$-th column replaced by the coordinates $\ip{e_l}{v}$, $l=1,\dots,k$, of $v$. Expanding along the $i$-th row gives
$\det(U^*V_i)=\ip{e_i}{v}$. Since $|\det U|=1$, the formula in (ii) gives
\[
 M\Bigl(q(v)+\sum_{l\ne i}q(e_l)\Bigr)=\frac{\pi^k}{k!}\,|\ip{e_i}{v}|^2=\frac{\pi^k}{k!}\,\ip{e_i}{q(v)e_i}.
\]
Write $a_j=q(v_j)$ and sum over $j$. The right side is linear in $q(v)$, so $N_i(X)=\frac{\pi^k}{k!}\ip{e_i}{Xe_i}$.
Since $\sum_l\ip{e_l}{Xe_l}=\tr X$, and $\tr X>0$ for $0\ne X\in\cone_k$, the formula for the fractions follows.

For the general probe, the span of $w_2,\dots,w_k$ is the orthogonal complement of $u$. Write $v=\ip{u}{v}u+v'$ with
$v'$ in this span. Then $\det[v,w_2,\dots,w_k]=\ip{u}{v}\det[u,w_2,\dots,w_k]$. With $R=[u,w_2,\dots,w_k]$ we have
$|\det R|^2=\det(R^*R)$, which is the Gram determinant of $u,w_2,\dots,w_k$. Since $u$ is a unit vector orthogonal to
all $w_i$, the matrix $R^*R$ is block diagonal with blocks $1$ and the Gram matrix of $w_2,\dots,w_k$. So
$|\det R|^2=G$, and
\[
 M\bigl(q(v)+q(w_2)+\dots+q(w_k)\bigr)=\frac{\pi^k}{k!}\,G\,|\ip{u}{v}|^2=\frac{\pi^k}{k!}\,G\,\ip{u}{q(v)u}.
\]
Summing over the parts $a_j=q(v_j)$ gives the claim.

\emph{Proof of \textup{(iv)}.} We first write the operator in coordinates. Let $X_{jj}=x_{jj}$ and
$X_{jl}=r_{jl}+\mathrm is_{jl}$ for $j<l$, with real $x_{jj},r_{jl},s_{jl}$. Write the entries of $Y$ in the same way,
with primes: $Y_{jj}=x'_{jj}$ and $Y_{jl}=r'_{jl}+\mathrm is'_{jl}$. For $j<l$ the entries $(j,l)$ and $(l,j)$
contribute $X_{jl}\overline{Y_{jl}}+\overline{X_{jl}}Y_{jl}$ to $\tr(XY)$, so
\[
 \tr(XY)=\sum_jx_{jj}x'_{jj}+2\sum_{j<l}\bigl(r_{jl}r'_{jl}+s_{jl}s'_{jl}\bigr).
\]
Let $\partial_X$ be the $k\times k$ matrix of differential operators with entries
\[
 (\partial_X)_{jj}=\frac{\partial}{\partial x_{jj}},\qquad
 (\partial_X)_{jl}=\frac12\Bigl(\frac{\partial}{\partial r_{jl}}+\mathrm i\frac{\partial}{\partial s_{jl}}\Bigr),\qquad
 (\partial_X)_{lj}=\frac12\Bigl(\frac{\partial}{\partial r_{jl}}-\mathrm i\frac{\partial}{\partial s_{jl}}\Bigr)
 \qquad(j<l).
\]
Then $(\partial_X)_{jl}e^{\tr(XY)}=Y_{jl}e^{\tr(XY)}$ for all $j,l$. The entries commute, so the determinant of the
matrix $\partial_X$ is a well-defined operator, and it satisfies $\det(\partial_X)e^{\tr(XY)}=\det(Y)e^{\tr(XY)}$. A
constant-coefficient operator is determined by its action on exponentials, so this is the operator in the statement. It
is homogeneous of order $k$.

Next we compute the Laplace transform of $\nu_k$. We identify $E_k$ with its dual by the pairing $\tr(XY)$. Then
$\cone_k$ is its own dual cone, and the interior of the dual cone is the set of positive definite matrices. Let $Y$ be
positive definite, with eigenvalues $\lambda_1,\dots,\lambda_k>0$. Since $\tr(vv^*Y)=v^*Yv$, a unitary change of
variables, which preserves Lebesgue measure, gives
\begin{equation}\label{eq:B-gauss}
 \Lap\nu_k(Y)=\int_{\C^k}e^{-v^*Yv}\,\dd^{2k}v=\prod_{j=1}^k\int_\C e^{-\lambda_j|z|^2}\,\dd^2z
 =\prod_{j=1}^k\frac{\pi}{\lambda_j}=\frac{\pi^k}{\det Y}.
\end{equation}

The measure $\nu_k$ is supported in $\cone_k$. It is tempered, because
$\nu_k(\{X:\tr X\le\rho\})=\vol\{|v|^2\le\rho\}=\pi^k\rho^k/k!$ grows polynomially in $\rho$.

The Laplace transform of a tempered distribution $u$ supported in $\cone_k$ is defined as follows. Let $\chi$ be a
smooth function on $E_k$ with bounded derivatives of all orders that equals $1$ on a neighborhood of $\cone_k$ and
vanishes at all points whose distance from $\cone_k$ is more than $1$. For positive definite $Y$ put
$\Lap u(Y)=u\bigl(\chi\,e^{-\tr(XY)}\bigr)$. The function $\chi\,e^{-\tr(XY)}$ of $X$ is a Schwartz function. Indeed, if
$X=X_0+R$ with $X_0\in\cone_k$ and $|R|\le1$ in the norm $|X|=(\tr X^2)^{1/2}$, and if $\lambda>0$ is the least
eigenvalue of $Y$, then $\tr(XY)\ge\lambda\tr X_0-|Y|\ge\lambda(|X|-1)-|Y|$, because $\tr X_0\ge|X_0|\ge|X|-1$. The value
$\Lap u(Y)$ does not depend on $\chi$, because two such functions agree near the support of $u$. For $u=\nu_k$ it is
the integral \eqref{eq:B-gauss}. A derivative
$\partial$ passes to the test function with a minus sign. The terms in which it falls on $\chi$ vanish near $\cone_k$
and do not contribute. And $-\partial$ acts on $e^{-\tr(XY)}$ as $\partial$ acts on
$e^{\tr(XY)}$, by multiplication with the same linear function of $Y$. So for positive definite $Y$
\[
 \Lap\bigl(\det(\partial_X)\nu_k\bigr)(Y)=\det(Y)\,\Lap\nu_k(Y)=\pi^k=\Lap(\pi^k\delta_0)(Y).
\]
Both $\det(\partial_X)\nu_k$ and $\pi^k\delta_0$ are tempered distributions supported in the closed pointed convex cone
$\cone_k$. On such distributions the Laplace transform is injective (\cite[p.~306, Proposition~6]{Schw}; see also
\cite{Vlad}). Hence
$\det(\partial_X)\nu_k=\pi^k\delta_0$.

Finally let $k=2$. Put $a=x_{11}$, $b=x_{22}$, $r=r_{12}$, $s=s_{12}$. Then
\[
 \det(\partial_X)=\partial_a\partial_b-\tfrac14(\partial_r+\mathrm i\partial_s)(\partial_r-\mathrm i\partial_s)
 =\partial_a\partial_b-\tfrac14(\partial_r^2+\partial_s^2).
\]
In the coordinates \eqref{eq:B-coords}, $a=t+z_1$, $b=t-z_1$, $r=z_2$ and $s=z_3$. The chain rule gives
$\partial_t=\partial_a+\partial_b$ and $\partial_{z_1}=\partial_a-\partial_b$, so
$\partial_t^2-\partial_{z_1}^2=4\partial_a\partial_b$. Therefore
\[
 \det(\partial_X)=\tfrac14\bigl(\partial_t^2-\partial_{z_1}^2-\partial_{z_2}^2-\partial_{z_3}^2\bigr)
 =\tfrac14(\partial_t^2-\Delta_z).
\]
In the same coordinates $\det X=t^2-|z|^2$, and $X\in\cone_2$ if and only if $t\ge|z|$, because the eigenvalues of $X$
are $t\pm|z|$. By (i), $M=\tfrac{\pi^2}2(t^2-|z|^2)$ on $\cone_2$. So Theorem~\ref{thm:two} applies with $c=\pi^2/2$ and
says that $\nu_2=8c\,G=4\pi^2G$, where $G$ is the retarded fundamental solution of $\partial_t^2-\Delta_z$. This agrees
with $\tfrac14(\partial_t^2-\Delta_z)\nu_2=\pi^2\delta_0$.
\end{proof}

Part (iv) is classical. In the language of Riesz distributions, let $R_s$ be the distribution supported in $\cone_k$
with Laplace transform $(\det Y)^{-s}$. Then \eqref{eq:B-gauss} says $\nu_k=\pi^kR_1$, and (iv) is the identity
$\det(\partial_X)R_1=R_0=\delta_0$ (\cite[Chapter~VII]{FK}). See also \cite{Gin}, \cite{ABG}, \cite{Muro}.

\begin{remark}\label{rem:probe}
In Theorem~\ref{thm:complex}(iii) the probe is the frame with one member removed, and the count, divided by the total,
is the probability of the removed member. For $k=2$ this is Proposition~\ref{prop:qubit}.
\end{remark}
\section{Every size: the other candidates fail}\label{sec:others}

Section~\ref{sec:complex} used vectors over the complex numbers. We now ask which other cones admit a measure that obeys
the rule. First we repeat the construction of Section~\ref{sec:complex} over the real numbers and the quaternions. Then
we treat all symmetric cones and all measures on their elementary records.

\subsection{Lists over the real numbers and the quaternions}

Let $\D$ be one of $\R,\C,\HH$, and let $d=\dim_\R\D\in\{1,2,4\}$. We fix the conventions once for all three cases. They
matter for $\HH$, where multiplication is not commutative.

\begin{itemize}
\item For $c\in\D$, $\overline c$ is the conjugate and $|c|^2=c\overline c=\overline cc$. We have
$\overline{bc}=\overline c\,\overline b$ and $|bc|=|b||c|$. For $\D=\R$ conjugation is the identity.
\item $\D^k$ is the space of column vectors. It is a right $\D$-module: scalars act on the right. Matrices over $\D$ act
on the left, so they give maps that are linear for right scalars. Every right $\D$-linear map $\D^k\to\D^k$ is given by
a matrix. ``Subspace'', ``span'' and ``basis'' refer to right scalars.
\item $A^*$ is the conjugate transpose, and $(AB)^*=B^*A^*$. The inner product is
$\ip{x}{y}=x^*y=\sum_i\overline{x_i}y_i$. It satisfies $\ip{x}{yc}=\ip{x}{y}c$, $\ip{y}{x}=\overline{\ip{x}{y}}$ and
$\ip{x}{Ay}=\ip{A^*x}{y}$. Put $|x|^2=\ip{x}{x}$. This is the Euclidean norm of $\D^k=\R^{dk}$. The inequality
$|\ip{x}{y}|\le|x||y|$ holds, by the triangle inequality in $\D$, $|\overline{x_i}y_i|=|x_i||y_i|$, and the real
Cauchy--Schwarz inequality. The Gram--Schmidt process works as usual, so every subspace $W$ has an orthonormal basis,
and $W^{\perp\perp}=W$.
\item A matrix $U$ is unitary if $U^*U=UU^*=I$. The unitary group is $\mathrm O(k)$, $\mathrm U(k)$ or $\mathrm{Sp}(k)$.
Unitary matrices preserve $|x|$, so they act on $\R^{dk}$ as orthogonal maps.
\item $\Herm_k(\D)$ is the real vector space of matrices with $X^*=X$. Its dimension is $k+\tfrac d2k(k-1)$. For such
$X$ and $u\in\D^k$ the number $u^*Xu$ equals its own conjugate, so it is real.
\end{itemize}

Let
\[
 \cone_k(\D)=\{ZZ^*:Z\in\D^{k\times N},\ N\ge1\}\subset\Herm_k(\D).
\]
A matrix $X\in\Herm_k(\D)$ lies in $\cone_k(\D)$ if and only if $u^*Xu\ge0$ for all $u\in\D^k$. Indeed
$u^*ZZ^*u=|Z^*u|^2\ge0$. Conversely, by the spectral theorem for $\Herm_k(\D)$, which holds for all three $\D$, we can
write $X=U\Lambda U^*$ with $U$ unitary and $\Lambda$ real diagonal. If $u^*Xu\ge0$ for all $u$, the entries of
$\Lambda$ are nonnegative, and $X=ZZ^*$ with $Z=U\Lambda^{1/2}$. So $\cone_k(\D)$ is the positive semidefinite cone. It
is closed, convex, pointed and generating, and its interior is the set of positive definite matrices, those with
$u^*Xu>0$ for all $u\ne0$. We use two consequences.

\begin{itemize}
\item If $A$ is an invertible matrix, then $Y\pre Z$ if and only if $AYA^*\pre AZA^*$.
\item For $w\in\D^k$, $ww^*\pre I$ if and only if $|w|\le1$. Indeed $u^*ww^*u=|\ip{w}{u}|^2\le|w|^2|u|^2$, so $|w|\le1$
is sufficient. The choice $u=w$ gives $|w|^4\le|w|^2$, so it is necessary.
\end{itemize}

Put $q(v)=vv^*$ for $v\in\D^k$, so that $q(v)_{ij}=v_i\overline{v_j}$. For $c\in\D$ we have
$q(vc)=vc\overline cv^*=|c|^2q(v)$. The elementary records of $\cone_k(\D)$ are the $q(v)$ with $v\ne0$. The proof is the
one in Section~\ref{sec:complex}. The only step to check is that $Y\in\cone_k(\D)$ with $Yu=0$ for all $u\perp v$ is a
nonnegative multiple of $vv^*$. The range of $Y$ is orthogonal to $v^\perp$, so $Yv=vc$ with $c\in\D$. Then
$v^*Yv=|v|^2c$ is real and nonnegative, so $c\ge0$ is real. The matrices $Y$ and $c|v|^{-2}vv^*$ agree on $v$ and on
$v^\perp$, so they are equal.

Let $\nu_{k,\D}$ be the image under $q$ of Lebesgue measure on $\D^k=\R^{dk}$. As before it is a nonzero positive Radon
measure concentrated on elementary records, because the trace of $q(v)$ is $|v|^2$. Let $M$ be its completion count, so
that $M(X)$ is the Lebesgue measure of $\{z\in\D^k:q(z)\pre X\}$. For $v_1,\dots,v_k\in\D^k$ let $V$ be the map
\[
 V:\D^k\to\D^k,\qquad V(c)=\sum_iv_ic_i .
\]
It is given by the matrix with columns $v_1,\dots,v_k$. It is right $\D$-linear, hence real-linear. Let $\det_\R V$ be
its determinant as a linear map of $\R^{dk}$. Let $\omega_m$ be the volume of the unit ball of $\R^m$.

\begin{proposition}\label{prop:lists}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $M\bigl(q(v_1)+\dots+q(v_k)\bigr)=\omega_{dk}\,|\det_\R V|$. Hence for $s>0$
\[
 M\bigl(s\,q(v_1)+q(v_2)+\dots+q(v_k)\bigr)=s^{d/2}\,M\bigl(q(v_1)+\dots+q(v_k)\bigr).
\]
\item \Aone{k} holds for every $\D$. \Atwo{k} holds if and only if $\D=\C$.
\item For an orthonormal frame $e_1,\dots,e_k$ of $\D^k$ and a unit vector $v$,
\[
 M\Bigl(q(v)+\sum_{l\ne i}q(e_l)\Bigr)=\omega_{dk}\,|\ip{e_i}{v}|^{d}.
\]
The total over $i$ is the same for every frame if and only if $d=2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The $(i,j)$ entry of $\sum_lq(v_l)$ is $\sum_l(v_l)_i\overline{(v_l)_j}$, so $\sum_lq(v_l)=VV^*$.

Suppose first that $V$ is invertible. Its inverse is again right $\D$-linear, so it is a matrix, and
$(V^{-1})^*=(V^*)^{-1}$. For $z\in\D^k$,
\[
 zz^*\pre VV^*\iff(V^{-1}z)(V^{-1}z)^*\pre I\iff|V^{-1}z|\le1 .
\]
So $\{z:q(z)\pre VV^*\}=V(\bar B)$, where $\bar B$ is the closed unit ball of $\R^{dk}$. Its Lebesgue measure is
$|\det_\R V|\,\omega_{dk}$.

Suppose now that $V$ is not invertible. Then its range $W$ is a proper right subspace of $\D^k$, of real codimension at
least $d$. Let $q(z)\pre VV^*$ and $u\in W^\perp$. Then $u^*V=0$, so
$0\le u^*(VV^*-zz^*)u=-(u^*z)\overline{(u^*z)}=-|u^*z|^2$. Hence $z\perp u$ for all $u\in W^\perp$, and
$z\in W^{\perp\perp}=W$. Since $W$ has Lebesgue measure zero, the count is zero. Also $\det_\R V=0$.

For the second claim, $s$ is real and positive, so $q(v_1\sqrt s)=s\,q(v_1)$. Replacing $v_1$ by $v_1\sqrt s$ replaces
$V$ by the composition of $c\mapsto(\sqrt s\,c_1,c_2,\dots,c_k)$ with $V$. The first map multiplies $d$ real coordinates
by $\sqrt s$, so its real determinant is $(\sqrt s)^d=s^{d/2}$.

(b) The function $\det_\R V$ is a real polynomial in the real coordinates of $v_1,\dots,v_k$. It is not identically
zero, because it equals $1$ when $V$ is the identity. So its zero set has Lebesgue measure zero, and $V$ is invertible
for almost every $(v_1,\dots,v_k)$. Then $V^*$ is invertible and $u^*VV^*u=|V^*u|^2>0$ for $u\ne0$. So $VV^*$ is
positive definite, that is, interior. This proves \Aone{k}.

Suppose that \Atwo{k} holds. Take a basis $v_1,\dots,v_k$ of $\D^k$ and put $a=q(v_1)$ and $b_i=q(v_i)$ for
$i=2,\dots,k$. By (a), $M_0=M(a+b_2+\dots+b_k)=\omega_{dk}|\det_\R V|>0$. The record $2a$ is itself elementary. So it has
the one-term decomposition $2a$ and the two-term decomposition $a+a$. By \Atwo{k} and (a) with $s=2$,
\[
 2^{d/2}M_0=M(2a+b_2+\dots+b_k)=M(a+b_2+\dots+b_k)+M(a+b_2+\dots+b_k)=2M_0 .
\]
Hence $d=2$, that is, $\D=\C$. Conversely, for $\D=\C$ the pair is $(\cone_k,\nu_k)$, and \Atwo{k} holds by
Theorem~\ref{thm:complex}.

(c) Put $v_l=\ip{e_l}{v}\in\D$, so that $v=\sum_le_lv_l$. Apply (a) to the list $e_1,\dots,e_k$ with $e_i$ replaced by
$v$. The corresponding map is $V(c)=vc_i+\sum_{l\ne i}e_lc_l$. Its coordinates in the frame are
\[
 \ip{e_l}{V(c)}=c_l+v_lc_i\quad(l\ne i),\qquad\ip{e_i}{V(c)}=v_ic_i .
\]
The change to frame coordinates is an orthogonal map of $\R^{dk}$, so it does not change $|\det_\R V|$. If we order the
coordinates with the $i$-th last, the matrix of real $d\times d$ blocks is block triangular. Its diagonal blocks are
identities and the map $c_i\mapsto v_ic_i$ of $\D=\R^d$. Since $|v_ic_i|=|v_i||c_i|$, this map is $|v_i|$ times an
orthogonal map, so the absolute value of its real determinant is $|v_i|^d$. This gives the formula.

The total over $i$ is therefore $\omega_{dk}\sum_i|\ip{e_i}{v}|^d$. For $d=2$ it equals $\omega_{2k}|v|^2=\omega_{2k}$
for every frame. Let $d\ne2$. Choose an orthonormal frame with $e_1=v$. Its total is $\omega_{dk}$. The vectors
$(e_1+e_2)/\sqrt2,\ (e_1-e_2)/\sqrt2,\ e_3,\dots,e_k$ also form an orthonormal frame. Their inner products with $v=e_1$
are $1/\sqrt2,1/\sqrt2,0,\dots,0$, so the total is $\omega_{dk}\cdot2\cdot2^{-d/2}=\omega_{dk}2^{1-d/2}$. This differs
from $\omega_{dk}$.
\end{proof}

\begin{remark}[Why lists]\label{rem:lists}
A list of $N$ vectors in $\D^k$ is a matrix $Z\in\D^{k\times N}$, with the vectors as columns. Two lists satisfy
$ZZ^*=Z'Z'^*$ if and only if, after padding with zero columns to a common length $N$, $Z'=ZU$ for a unitary $U$ over
$\D$. One direction is clear. For the other, $|Z^*u|^2=u^*ZZ^*u=|Z'^*u|^2$ for all $u$. So $Z^*u\mapsto Z'^*u$ is a
well-defined isometric linear map from $\range Z^*$ onto $\range Z'^*$. It extends to a unitary $U'$ of $\D^N$ with
$U'Z^*=Z'^*$, and $U=U'^*$ works. So $ZZ^*$ is what is left of a list when its slots may be mixed by unitaries, and
concatenating lists adds these records.

By Frobenius's theorem $\R,\C,\HH$ are the only finite-dimensional associative real division algebras. An irreducible
algebra of real matrices is the algebra of all $k\times k$ matrices over such a division algebra, acting on $\D^k$. So
these are the three kinds of lists in an irreducible real matrix algebra.

The exponent $d/2$ in Proposition~\ref{prop:lists}(a) corresponds to the rule ``weight $=|\text{amplitude}|^d$'' in
Proposition~\ref{prop:lists}(c). The square in the Born rule is the case $d=2$.
\end{remark}

\subsection{All symmetric cones}

A \emph{symmetric cone} is the closure $\cone$ of an open convex cone $\Omega$ in a finite-dimensional real vector space
$V$ such that $\Omega$ is self-dual for some inner product and homogeneous under its linear automorphism group.
Equivalently, by a theorem of Koecher and Vinberg (\cite{FK}), $\Omega$ is the interior of the cone of squares of a
Euclidean Jordan algebra structure on $V$, with identity element $e$. These are the state spaces of the
finite-dimensional quantum-like theories of Jordan, von Neumann and Wigner \cite{JNW}.

We write $\tr$ and $\Delta$ for the trace and the determinant of the Jordan algebra, and $(x|y)=\tr(xy)$ for the trace
inner product, where $xy$ is the Jordan product. The function $\Delta$ is not to be confused with the Laplace operator
$\Delta_z$. The cone $\cone$ is its own dual for $(\cdot|\cdot)$. Lebesgue measure $\dd x$ on $V$ is normalized by this
inner product. We use the following facts, all from \cite{FK}.

\begin{enumerate}[label=\textup{(F\arabic*)}]
\item (Spectral theorem.) Every $x\in V$ is $\sum_{i=1}^r\lambda_ic_i$ with real $\lambda_i$ and a Jordan frame
$c_1,\dots,c_r$, that is, primitive orthogonal idempotents with $\sum_ic_i=e$. The number $r$ is the rank of $V$. The
$\lambda_i$ are the eigenvalues of $x$, and they are determined by $x$ up to order. We have $x\in\cone$ if and only if
all $\lambda_i\ge0$, and $x\in\Omega$ if and only if all $\lambda_i>0$. Also $\Delta(x)=\prod_i\lambda_i$ and
$\tr x=\sum_i\lambda_i$. Every primitive idempotent belongs to a Jordan frame. The elementary records are the positive
multiples of primitive idempotents.
\item $\cone$ is a product of irreducible symmetric cones, and each extreme ray lies in one factor.
\item An irreducible symmetric cone of rank one is a half-line. An irreducible symmetric cone of rank $r\ge2$ has
dimension $n=r+\tfrac d2r(r-1)$ for an integer $d\ge1$, and is one of the following: the Lorentz cone in dimension
$n\ge3$ ($r=2$, $d=n-2$); $\Herm_r(\R)_+$, $\Herm_r(\C)_+$, $\Herm_r(\HH)_+$ with $r\ge3$ ($d=1,2,4$);
$\Herm_3(\OO)_+$ ($d=8$). The Lorentz cones of dimension $3,4,6$ are $\Herm_2(\R)_+$, $\Herm_2(\C)_+$,
$\Herm_2(\HH)_+$. So $d=2$ exactly for $\Herm_r(\C)_+$, $r\ge2$.
\item The linear automorphism group $G$ of $\Omega$ is transitive on $\Omega$ and maps extreme rays to extreme rays.
\item Let $\cone$ be irreducible. For $y\in\Omega$ and real $s>\tfrac d2(r-1)$,
\[
 \int_\Omega e^{-(x|y)}\Delta(x)^{s-n/r}\,\dd x=\Gamma_\Omega(s)\Delta(y)^{-s},\qquad 0<\Gamma_\Omega(s)<\infty .
\]
\item (Gindikin \cite{Gin}.) Let $\cone$ be irreducible. For every real $s$ there is a tempered distribution $R_s$
supported in $\cone$ with Laplace transform $\Delta(y)^{-s}$ on $\Omega$. It is a positive measure if and only if
\[
 s\in\bigl\{0,\tfrac d2,\dots,\tfrac d2(r-1)\bigr\}\cup\bigl(\tfrac d2(r-1),\infty\bigr).
\]
For $s=j\tfrac d2$, $0\le j\le r-1$, it is concentrated on the records of rank exactly $j$, that is, with exactly $j$
nonzero eigenvalues. For $s>\tfrac d2(r-1)$ it is $\Gamma_\Omega(s)^{-1}\Delta(x)^{s-n/r}\,\dd x$ on $\Omega$.
\end{enumerate}

Here $\Herm_r(\cdot)_+$ is the cone of positive semidefinite matrices, so $\Herm_r(\D)_+=\cone_r(\D)$ for
$\D=\R,\C,\HH$.

\begin{theorem}\label{thm:symmetric}
Let $\cone$ be a symmetric cone of dimension $n\ge2$, let $\nu$ be a nonzero positive Radon measure concentrated on
elementary records, and let $k\ge2$. If \Aone{k} and \Atwo{k} hold, then $\cone$ is linearly isomorphic to
$\Herm_k(\C)_+$, and under this isomorphism $\nu$ is a positive multiple of $\nu_k$ and $M=c\det$ on $\cone$ with $c>0$.
\end{theorem}

\begin{proof}
\emph{Step 0. The cone is irreducible.} Suppose $\cone=\cone'\times\cone''$ with both factors nonzero. By (F2) every
elementary record lies in $\cone'\times\{0\}$ or in $\{0\}\times\cone''$. So $\nu=\nu'+\nu''$, where $\nu'$ and $\nu''$
are the restrictions of $\nu$ to these two sets. One of them is nonzero, say $\nu'$. Then the set
$(\cone'\times\{0\})^k$ has positive $\nu^{\otimes k}$-measure. The sum of any $k$ elements of $\cone'\times\{0\}$ lies
in $\cone'\times\{0\}$, which is contained in $\partial\cone$. This contradicts \Aone{k}. So $\cone$ is irreducible. Its
rank $r$ is at least $2$, because $n\ge2$ and an irreducible symmetric cone of rank one is a half-line.

\emph{Step 1. $k=r$.} We first show that a sum of $j<r$ elementary records is never interior. Let $y=\sum_{i=1}^ja_i$
be interior, with elementary $a_i$. By (F4) there is $g\in G$ with $gy=e$, and each $ga_i$ is elementary. So
$e=\sum_{i=1}^j\mu_ip_i$ with $\mu_i>0$ and primitive idempotents $p_i$. For each $i$ we have $\mu_ip_i\pre e$. Complete
$p_i$ to a Jordan frame. In this frame $e-\mu_ip_i$ has the eigenvalue $1-\mu_i$ on $p_i$ and $1$ on the other members.
So $1-\mu_i\ge0$. Taking traces, and using $\tr p_i=1$, we get $r=\tr e=\sum_{i=1}^j\mu_i\le j$.

Since $\nu\ne0$, \Aone{k} gives $k$ elementary records with interior sum. Hence $k\ge r$. Suppose $k>r$. By (F1) every
nonzero record is a sum of at most $r\le k-1$ elementary records, so $M=0$ on $\cone\setminus\{0\}$ by
Lemma~\ref{lem:basic}(b). But Lemma~\ref{lem:basic}(d) gives elementary $a_1,\dots,a_k$ with
$M(a_1+\dots+a_k)=T(a_1,\dots,a_k)>0$. This is a contradiction. So $k=r$.

\emph{Step 2. $M=c\Delta$ on $\cone$ with $c>0$.} Let $x=\sum_{i=1}^r\lambda_ic_i\in\cone$ as in (F1). If all
$\lambda_i>0$, then the $\lambda_ic_i$ are elementary. Since $k=r$, Lemma~\ref{lem:basic}(a) gives
\[
 M(x)=T(\lambda_1c_1,\dots,\lambda_rc_r)=\lambda_1\cdots\lambda_r\,T(c_1,\dots,c_r)
 =\Delta(x)\,M(c_1+\dots+c_r)=\Delta(x)M(e).
\]
If some $\lambda_i=0$ and $x\ne0$, then $x$ is a sum of fewer than $r=k$ elementary records, and $M(x)=0=\Delta(x)M(e)$
by Lemma~\ref{lem:basic}(b). If $x=0$, then $M(0)=\nu(\{0\})=0$, because $0$ is not elementary. So $M=c\Delta$ on
$\cone$ with $c=M(e)$. Since $e$ is interior, the sets $[0,me]$ increase to $\cone$ as $m\to\infty$, by
Remark~\ref{rem:cover}. Hence $m^rM(e)=M(me)\to\nu(\cone)>0$, and $c=M(e)>0$.

\emph{Step 3. The Laplace transform of $\nu$.} By Section~\ref{sec:setting},
$M(x)=\int\mathbf 1_\cone(x-z)\,\dd\nu(z)$ for all $x\in V$. Fix $y\in\Omega$. All integrands below are nonnegative, so
Tonelli's theorem gives
\[
 \int_Ve^{-(x|y)}M(x)\,\dd x=\int_Ve^{-(z|y)}\int_Ve^{-(x-z|y)}\mathbf 1_\cone(x-z)\,\dd x\,\dd\nu(z)
 =\Lap\nu(y)\,\Lap(\mathbf 1_\cone)(y).
\]
By Step 2 the left side is $c\,\Lap(\Delta\mathbf 1_\cone)(y)$. The boundary of $\cone$ has Lebesgue measure zero, so
both transforms of functions can be computed on $\Omega$. Since $\tfrac nr=1+\tfrac d2(r-1)>\tfrac d2(r-1)$, (F5) applies
with $s=\tfrac nr$ and with $s=\tfrac nr+1$:
\[
 \Lap(\mathbf 1_\cone)(y)=\Gamma_\Omega(\tfrac nr)\Delta(y)^{-n/r},\qquad
 \Lap(\Delta\mathbf 1_\cone)(y)=\Gamma_\Omega(\tfrac nr+1)\Delta(y)^{-n/r-1}.
\]
Both are finite and positive. Hence $\Lap\nu(y)$ is finite and
\begin{equation}\label{eq:B-laplace}
 \Lap\nu(y)=\frac{K}{\Delta(y)},\qquad K=\frac{c\,\Gamma_\Omega(\frac nr+1)}{\Gamma_\Omega(\frac nr)}>0
 \qquad(y\in\Omega).
\end{equation}
The measure $\nu$ is tempered. Indeed, for $\rho>0$ we have $\exp(-\tr(x)/\rho)\ge\exp(-1)$ when $\tr x\le\rho$, and
$\tr x=(x|e)$, so
\[
 \nu(\{x\in\cone:\tr x\le\rho\})\le\exp(1)\,\Lap\nu(\rho^{-1}e)=\exp(1)\,K\rho^r .
\]
Thus $\nu$ and $KR_1$ are tempered distributions supported in $\cone$ with the same
Laplace transform on $\Omega$, defined as in the proof of Theorem~\ref{thm:complex}(iv). The Laplace transform is
injective on such distributions (\cite[p.~306, Proposition~6]{Schw}; see also \cite{Vlad}). So $\nu=KR_1$. This
identification is used only in the first proof of Step~4 below; the second proof, in Remark~\ref{rem:elementary}, and
Step~5 use only \eqref{eq:B-laplace}.

\emph{Step 4. $d=2$.} By Step 3, $R_1=K^{-1}\nu$ is a positive measure concentrated on elementary records, that is, on
the records of rank one. It is not zero. We compare this with (F6) at $s=1$, for each value of $d\ge1$ and $r\ge2$.
\begin{itemize}
\item $d=1$, $r=2$. This is the Lorentz cone of dimension $3$, that is, $\Herm_2(\R)_+$. Here $1>\tfrac d2(r-1)=\tfrac12$,
so $R_1$ has a positive density on $\Omega$. It is not concentrated on rank one.
\item $d=1$, $r\ge3$. This is $\Herm_r(\R)_+$. Here $1=2\cdot\tfrac d2$ and $2\le r-1$, so $R_1$ is concentrated on the
records of rank two. It is not concentrated on rank one.
\item $d\ge3$. These are the Lorentz cones of dimension $n=d+2\ge5$, which include $\Herm_2(\HH)_+$, and the cones
$\Herm_r(\HH)_+$ with $r\ge3$ ($d=4$) and $\Herm_3(\OO)_+$ ($d=8$). Here $0<1<\tfrac d2\le\tfrac d2(r-1)$. So $1$ is
not in the set in (F6), and $R_1$ is not a positive measure.
\item $d=2$. These are the Lorentz cone of dimension $4$, that is, $\Herm_2(\C)_+$, and the cones $\Herm_r(\C)_+$ with
$r\ge3$. Here $1=1\cdot\tfrac d2$ and $1\le r-1$, so $R_1$ is a positive measure concentrated on rank one.
\end{itemize}
By (F3) this list contains every irreducible symmetric cone of rank at least two. Only the last case is possible. So
$d=2$ and $\cone$ is linearly isomorphic to $\Herm_r(\C)_+=\Herm_k(\C)_+$. Remark~\ref{rem:elementary} gives a second
proof of this step, by a direct computation that does not use (F6).

\emph{Step 5. The measure.} The conditions \Aone{k} and \Atwo{k}, the property of being elementary, and the count are
preserved by linear isomorphisms of cones. So we may assume $V=\Herm_k(\C)$ and $\cone=\cone_k$, with the usual Jordan
product $\tfrac12(XY+YX)$. Then $\Delta=\det$ and $(X|Y)=\tr(XY)$. Steps 2 and 3 apply and give $\Lap\nu(Y)=K/\det Y$
for positive definite $Y$, with some $K>0$. By \eqref{eq:B-gauss}, $\Lap\nu_k(Y)=\pi^k/\det Y$. Hence
$\nu=(K/\pi^k)\nu_k$ by injectivity of the Laplace transform. By Theorem~\ref{thm:complex}(i), $M=c\det$ on $\cone$ with
$c=K/k!>0$.
\end{proof}

\begin{remark}[Step 4 without Gindikin's theorem]\label{rem:elementary}
Let $\cone=\Herm_r(\D)_+$ with $\D\in\{\R,\C,\HH\}$ and $r\ge2$, and let $(x|y)=\operatorname{Re}\tr(xy)$. Then the
identity \eqref{eq:B-laplace} alone gives $d=2$, by the following computation.

Let $p(x)=x_{11}x_{22}-|x_{12}|^2$. This polynomial vanishes on elementary records, because $x=vv^*$ has
$x_{11}=|v_1|^2$, $x_{22}=|v_2|^2$ and $x_{12}=v_1\overline{v_2}$. Let $\epsilon_1,\dots,\epsilon_d$ be the standard real
basis of $\D$, and write $x_{ij}=\sum_{c=1}^d(x_{ij})_c\,\epsilon_c$ for $i<j$, and the same for $y$. The diagonal entries
are real. For $i<j$ the entries $(i,j)$ and $(j,i)$ contribute
$\operatorname{Re}(x_{ij}\overline{y_{ij}}+\overline{x_{ij}}y_{ij})=2\sum_c(x_{ij})_c(y_{ij})_c$ to $(x|y)$. So
\[
 (x|y)=\sum_ix_{ii}y_{ii}+2\sum_{i<j}\sum_{c=1}^d(x_{ij})_c(y_{ij})_c .
\]
Define
\[
 P=\frac{\partial}{\partial y_{11}}\frac{\partial}{\partial y_{22}}
 -\frac14\sum_{c=1}^d\frac{\partial^2}{\partial(y_{12})_c^2}.
\]
Applied to $e^{-(x|y)}$, the first term gives the factor $x_{11}x_{22}$, and the second gives the factor
\[
 -\frac14\sum_{c=1}^d\bigl(2(x_{12})_c\bigr)^2=-|x_{12}|^2 .
\]
So $Pe^{-(x|y)}=p(x)e^{-(x|y)}$.

We may apply $P$ under the integral in $\Lap\nu(y)=\int e^{-(x|y)}\dd\nu(x)$. To see this, fix $y_0\in\Omega$ and choose
$\delta>0$ with $y_1=y_0-2\delta e\in\Omega$, where $e$ is the identity matrix. The set of $y$ with
$y-(y_0-\delta e)\in\Omega$ is an open neighborhood of $y_0$. For such $y$ and $x\in\cone$, self-duality gives
$(x|y)\ge(x|y_0-\delta e)=(x|y_1)+\delta\tr x$. With $|x|=(x|x)^{1/2}$ we have $|x|\le\tr x$ on $\cone$, because the
eigenvalues are nonnegative. The derivatives of order at most two of $e^{-(x|y)}$ in $y$ are bounded by a constant times
$(1+|x|)^2e^{-(x|y)}$, and hence by
\[
 \mathrm{const}\cdot(1+\tr x)^2e^{-\delta\tr x}e^{-(x|y_1)}\le\mathrm{const}'\cdot e^{-(x|y_1)} .
\]
The last function is $\nu$-integrable, because $\Lap\nu(y_1)<\infty$. So dominated convergence allows differentiation
under the integral. Since $\nu$ is concentrated on elementary records, where $p=0$, we get
\[
 P\Lap\nu(y)=\int p(x)e^{-(x|y)}\,\dd\nu(x)=0\qquad(y\in\Omega).
\]

On the other hand $\Lap\nu=K/\Delta$. Let $y$ be a matrix that differs from the identity only in the entries
$(1,1),(2,2),(1,2),(2,1)$. Then $\Delta(y)=\theta$ with $\theta=y_{11}y_{22}-|y_{12}|^2$. For $\D=\R$ and $\D=\C$ this
is the ordinary determinant. For $\D=\HH$ the entries of $y$ lie in the real subalgebra of $\HH$ generated by $y_{12}$,
which is $\R$ or a copy of $\C$. So $y$ is a Hermitian matrix over this copy, and the spectral theorem writes
$y=\sum_{i=1}^r\lambda_i\,u_iu_i^*$ with an orthonormal basis $u_1,\dots,u_r$ whose entries lie in the copy. The matrices
$u_iu_i^*$ are orthogonal idempotents of $\Herm_r(\HH)$ with sum $e$. Each is nonzero, the trace of a nonzero idempotent
is a positive integer, and $\tr e=r$, so each has trace one and is primitive. By the uniqueness of eigenvalues in (F1),
$\Delta(y)=\lambda_1\cdots\lambda_r$. This is the determinant of $y$ as a matrix over the copy of $\C$, that is,
$\theta$. Direct computation gives
\[
 \frac{\partial}{\partial y_{11}}\frac{\partial}{\partial y_{22}}\theta^{-1}=-\theta^{-2}+2y_{11}y_{22}\theta^{-3},\qquad
 \frac{\partial^2}{\partial(y_{12})_c^2}\theta^{-1}=2\theta^{-2}+8(y_{12})_c^2\theta^{-3}.
\]
At $y=I$, where $\theta=1$ and $y_{12}=0$, these are $1$ and $2$. So
\[
 0=P(K/\Delta)(I)=K\Bigl(1-\frac14\cdot d\cdot2\Bigr)=K\Bigl(1-\frac d2\Bigr),
\]
and $d=2$. For the Lorentz cones the same computation is Step 3 of the proof of Theorem~\ref{thm:two}, with $n=d+2$.

The computation also covers $\Herm_3(\OO)_+$, with $d=8$. Here $V$ is the space of Hermitian $3\times3$ matrices over the
octonions, with Jordan product $x\circ y=\tfrac12(xy+yx)$, and the trace is the sum of the diagonal entries \cite{FK}.
The entries of a matrix square are $(x^2)_{ii}=x_{ii}^2+\sum_{j\ne i}|x_{ij}|^2$, so
$\tr(x^2)=\sum_ix_{ii}^2+2\sum_{i<j}|x_{ij}|^2$, and $(x|y)=\tr(x\circ y)$ has the coordinate expression displayed above
with $d=8$. A direct computation with these formulas gives, for every $x\in V$,
\[
 (x^2)_{33}-\tr(x)\,x_{33}+\tfrac12\bigl(\tr(x)^2-\tr(x^2)\bigr)=x_{11}x_{22}-|x_{12}|^2=p(x).
\]
A primitive idempotent $c$ has $c^2=c$ and $\tr c=1$, so the left side vanishes at $x=c$. Hence $p$ vanishes on
elementary records, by (F1) and homogeneity. The argument for differentiation under the integral is unchanged, so again
$P\Lap\nu=0$ on $\Omega$. Now let $y$ differ from the identity only in the entries $(1,1),(2,2),(1,2),(2,1)$. The
entries of $y$ lie in the real subalgebra of $\OO$ generated by $y_{12}$, which is $\R$ or a copy of $\C$. So $y$
lies in a copy of $\Herm_3(\C)$ inside $V$ that is closed under the Jordan product and contains $e$. The spectral
theorem for complex Hermitian matrices writes $y=\sum_{i=1}^3\lambda_ic_i$ with orthogonal nonzero idempotents $c_i$ in
this copy whose sum is $e$. The trace of a nonzero idempotent of $V$ is a positive integer, and $\tr e=3$, so each
$\tr c_i=1$ and each $c_i$ is primitive in $V$. By the uniqueness of eigenvalues in (F1),
$\Delta(y)=\lambda_1\lambda_2\lambda_3=y_{11}y_{22}-|y_{12}|^2=\theta$. The computation above now gives
$0=K(1-\tfrac82)=-3K$, which contradicts $K>0$.

Thus Step~4 of the proof of Theorem~\ref{thm:symmetric} holds for every irreducible symmetric cone of rank at least two
without (F6): the Lorentz cones are covered by Step~3 of the proof of Theorem~\ref{thm:two}, and all other cases by
this remark. Step~5 uses only \eqref{eq:B-laplace} and \eqref{eq:B-gauss}. So with this remark the proof of
Theorem~\ref{thm:symmetric} uses (F1) to (F5) and does not use (F6).
\end{remark}

\begin{corollary}\label{cor:candidates}
Real quantum theory ($\Herm_r(\R)_+$, $r\ge2$), quaternionic quantum theory ($\Herm_r(\HH)_+$, $r\ge2$), the exceptional
cone $\Herm_3(\OO)_+$, and the Lorentz cones of every dimension $n\ge2$ other than four admit no nonzero positive Radon measure
on elementary records that satisfies \Aone{k} and \Atwo{k}, for any $k\ge2$.
\end{corollary}

\begin{proof}
All these cones are symmetric, and their dimension is at least $2$. Suppose that one of them admits such a measure for
some $k\ge2$. By Step 0 of the proof of Theorem~\ref{thm:symmetric} it is irreducible. This excludes the Lorentz cone of
dimension two, which is a product of two half-lines. By Step 4 of that proof its constant $d$ is $2$. But by (F3) the
constant is $1$ for $\Herm_r(\R)_+$, $4$ for $\Herm_r(\HH)_+$, $8$ for $\Herm_3(\OO)_+$, and $n-2\ne2$ for the Lorentz
cone of dimension $n\ge3$, $n\ne4$. This is a contradiction.
\end{proof}
\section{Size two is the spacetime case}\label{sec:spacetime}

Recall from Section~\ref{sec:setting} that a face of $\cone_k$ is a nonempty convex cone $F\subset\cone_k$ that contains
$0$ and has the following property: if $Y,Z\in\cone_k$ and $Y+Z\in F$, then $Y\in F$ and $Z\in F$.
For a complex subspace $W\subset\C^k$ put $F_W=\{X\in\cone_k:\range X\subset W\}$.

\begin{proposition}\label{prop:spacetime}
For $k\ge2$ let $\cone_k=\Herm_k(\C)_+$ with the count $M=(\pi^k/k!)\det$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The faces of $\cone_k$ are the sets $F_W$, where $W\subset\C^k$ is a complex subspace. The face $F_W$ is linearly
isomorphic to $\Herm_m(\C)_+$ with $m=\dim W$, of real dimension $m^2$ \textup{(\cite{Bar})}. For $m=0$ this is
$\{0\}$, and for $m=1$ it is a half-line.
\item The following are equivalent:
 \begin{enumerate}[label=\textup{(\arabic*)}]
 \item $k=2$;
 \item $\cone_k$ is linearly isomorphic to a Lorentz cone $\{t\ge|z|\}$;
 \item every nonzero record on the boundary of $\cone_k$ is elementary;
 \item the boundary of $\cone_k$ contains no segment other than segments of rays from the origin;
 \item $M$ is a quadratic form;
 \item a nonzero multiple of $\nu_k$ is a fundamental solution of some differential operator of order two with
 constant coefficients.
 \end{enumerate}
\item \textup{(Pairs.)} For every $k$ and every two non-proportional elementary records $a=q(v)$ and $b=q(w)$, the
smallest face containing $a+b$ is $F_{\operatorname{span}(v,w)}\cong\Herm_2(\C)_+$. It is a four-dimensional Lorentz
cone, on which the determinant of the $2\times2$ compression is the Lorentz form. Its own measure $\nu_2$ satisfies the
size-two rule.
\end{enumerate}
\end{proposition}

\begin{proof}
We use two facts about $Y,Z\in\cone_k$. First, if $u^*Yu=0$ then $Yu=0$. Second, $\range(Y+Z)=\range Y+\range Z$. For
the second, $u\in\ker(Y+Z)$ gives $u^*Yu+u^*Zu=0$, hence $Yu=Zu=0$. So $\ker(Y+Z)=\ker Y\cap\ker Z$. Now take
orthogonal complements.

(a) This is standard (\cite{Bar}). We include the proof. The set $F_W$ is a convex cone that contains $0$. If
$Y,Z\in\cone_k$ and $Y+Z\in F_W$, then $\range Y\subset\range(Y+Z)\subset W$, and the same holds for $Z$. So $F_W$ is a
face.

Conversely let $F$ be a face. Choose $X\in F$ of maximal rank and put $W=\range X$. If $Y\in F$, then $X+Y\in F$ and
$\range(X+Y)=W+\range Y$. By maximality $\range Y\subset W$. So $F\subset F_W$. Now let $Z\in F_W$. The matrix $X$ maps
$W$ to itself and is positive definite there, and both $X$ and $Z$ vanish on $W^\perp$. So $X-\varepsilon Z\in\cone_k$
for some $\varepsilon>0$. Since $X=(X-\varepsilon Z)+\varepsilon Z\in F$ and $F$ is a face, $\varepsilon Z\in F$. Since
$F$ is a cone, $Z\in F$. So $F=F_W$.

Let $m=\dim W$. If $m=0$, then $F_W=\{0\}$. If $m\ge1$, let $J$ be a $k\times m$ matrix whose columns are an orthonormal
basis of $W$. Then $J^*J=I$, and $JJ^*$ is the orthogonal projection onto $W$. If $X\in F_W$, then $X=JJ^*X=XJJ^*$, where
the second equality is the adjoint of the first. Hence the linear maps
\begin{equation}\label{eq:B-compress}
 X\mapsto J^*XJ,\qquad X'\mapsto JX'J^*
\end{equation}
are inverse to each other between $F_W$ and $\cone_m$. They extend to inverse linear maps between the linear spans. The
span of $\cone_m$ is $\Herm_m(\C)$, of real dimension $m^2$.

(b) \emph{\textup{(1)} implies \textup{(2)}.} In the coordinates \eqref{eq:B-coords} the eigenvalues of
$X\in\Herm_2(\C)$ are $t\pm|z|$. So $\cone_2=\{t\ge|z|\}$ in $\R\times\R^3$.

\emph{\textup{(2)} implies \textup{(3)} and \textup{(4)}.} Linear isomorphisms preserve the boundary, elementary records
and segments of rays from the origin. So it is enough to consider the Lorentz cone $\{t\ge|z|\}$. Its boundary is
$\{t=|z|\}$. Let $x_1=(t_1,z_1)$ and $x_2=(t_2,z_2)$ be in the cone with $x_1+x_2$ on the boundary. Then
\[
 t_1+t_2=|z_1+z_2|\le|z_1|+|z_2|\le t_1+t_2 .
\]
So equality holds throughout. Hence $t_i=|z_i|$, and $z_1,z_2$ are nonnegative multiples of one vector. So $x_1$ and
$x_2$ lie on one ray from the origin, and both are nonnegative multiples of $x_1+x_2$ if that sum is not zero. This
proves (3). For (4), let a segment with endpoints $y_1\neq y_2$ lie in the boundary. Apply the argument to
$x_1=\tfrac12y_1$ and $x_2=\tfrac12y_2$, whose sum is the midpoint. So $y_1$ and $y_2$ lie on one ray from the origin,
and the segment is a segment of that ray.

\emph{\textup{(3)} implies \textup{(1)}, and \textup{(4)} implies \textup{(1)}.} Let $k\ge3$, and let $e_1,e_2$ be
orthonormal. The record $q(e_1)+q(e_2)$ has rank $2<k$, so it is on the boundary of $\cone_k$. It is nonzero, and it is
not elementary, because elementary records have rank one. So (3) fails. The points $(1-\tau)q(e_1)+\tau q(e_2)$,
$0\le\tau\le1$, have rank at most $2<k$. So the segment from $q(e_1)$ to $q(e_2)$ lies in the boundary. Its endpoints
are not proportional, so it is not a segment of a ray from the origin. So (4) fails.

\emph{\textup{(1)} is equivalent to \textup{(5)}.} For $k=2$, $\det$ is a quadratic form on $\Herm_2(\C)$, namely
$t^2-|z|^2$ in the coordinates \eqref{eq:B-coords}. Conversely, if $M$ is the restriction of a quadratic form to
$\cone_k$, then $M(sI)=s^2M(I)$ for $s>0$. But $M(sI)=s^kM(I)$ and $M(I)=\pi^k/k!\ne0$. So $k=2$.

\emph{\textup{(1)} is equivalent to \textup{(6)}.} A differential operator with constant coefficients on $E_k$ has the
form $P(\partial_X)$ with a polynomial $P$ on $E_k$, where $P(\partial_X)e^{\tr(XY)}=P(Y)e^{\tr(XY)}$; its order is the
degree of $P$. Suppose $P(\partial_X)\nu_k=c\,\delta_0$ with a constant $c$. Taking Laplace transforms as in the proof of
Theorem~\ref{thm:complex}(iv) gives $P(Y)\,\pi^k/\det Y=c$ for all positive definite $Y$. So $P=(c/\pi^k)\det$ on a
nonempty open set, and hence as polynomials. Together with Theorem~\ref{thm:complex}(iv) this shows that the operators
with constant coefficients that have a nonzero multiple of $\nu_k$ as a fundamental solution are exactly the nonzero
multiples of $\det(\partial_X)$. The determinant is a nonzero homogeneous polynomial of degree $k$, so these operators
have order $k$, and one of order two exists if and only if $k=2$. The case $c=0$ shows in addition that no nonzero
operator with constant coefficients annihilates $\nu_k$. Constant coefficients are needed in this last statement: since
$\nu_k(sA)=s^k\nu_k(A)$ for $s>0$, every $\nu_k$ satisfies a first-order equation of Euler type, whose coefficients are
not constant.

(c) Since $a$ and $b$ are not proportional, $v$ and $w$ are linearly independent. Indeed, $w=\lambda v$ with
$\lambda\in\C$ would give $q(w)=|\lambda|^2q(v)$. So $W=\operatorname{span}(v,w)$ has complex dimension two. By the
second fact above, $\range(a+b)=\C v+\C w=W$. So $a+b\in F_{W'}$ if and only if $W\subset W'$. By (a), $F_W$ is
therefore the smallest face containing $a+b$. By (a) again, $F_W$ is linearly isomorphic to $\cone_2=\Herm_2(\C)_+$,
through the compression $X\mapsto J^*XJ$ of \eqref{eq:B-compress}. In the coordinates \eqref{eq:B-coords} for
$J^*XJ\in\Herm_2(\C)$, the face is $\{t\ge|z|\}$ in $\R\times\R^3$, and $\det(J^*XJ)=t^2-|z|^2$. A different choice of
$J$ replaces $J^*XJ$ by $U^*J^*XJU$ with a unitary $U$. This does not change the determinant.

Finally, let $\nu_2$ also denote the image of the measure $\nu_2$ on $\cone_2$ under $X'\mapsto JX'J^*$. It does not
depend on $J$, because Lebesgue measure on $\C^2$ is invariant under unitary maps. By Theorem~\ref{thm:complex} with
$k=2$, the pair $(F_W,\nu_2)$ satisfies \Aone{2} and \Atwo{2}. For $k\ge3$ this measure is not a restriction of $\nu_k$,
because $\nu_k(F_W)=0$ by Lemma~\ref{lem:basic}(b).
\end{proof}

\emph{Interpretation.} This paragraph is a reading of the proposition and is not used elsewhere. In size two, the
nonzero records on the boundary are exactly the elementary ones, which we can read as light rays. Every interior record
is a sum of two of them. The count is the quadratic form of a spacetime metric, up to a constant factor, and the measure
propagates by a wave equation. In larger sizes the cone is not a light cone. But any two non-proportional elementary
records already lie in a four-dimensional light cone of their own.
\section{The rule for the links of a random order}\label{sec:links}

In Sections~\ref{sec:setting} to~\ref{sec:spacetime} the measure $\nu$ on the elementary records is part of the data.
In this section it is not. The only data are the cone and Lebesgue measure. The records are still the vectors of the
cone; we also call them \emph{steps}. The count of a step is now the normalised limit of the expected number of links
of a random sample of the order that lie below the step. We show that the rule of size two again gives the light
cone of dimension four (Theorem~\ref{thm:links}), and that for this cone the count of this section is the count of
Theorem~\ref{thm:two} (Remark~\ref{rem:samemeasure}). At size three the two counts part ways
(Remark~\ref{rem:linksizes}). We then apply the result to orders that are not flat
(Theorem~\ref{thm:selfsimilar} and Corollary~\ref{cor:metric}).

\subsection{Links and their counts}

Let $E=\R^n$ with $n\ge2$, and let $\cone\subset E$ be a closed convex cone that is pointed and generating, as in
Section~\ref{sec:setting}. We write $|A|$ for the Lebesgue measure of $A\subset E$. For $x\in\cone$ put
\[
 W(x)=|[0,x]| .
\]

\begin{lemma}\label{lem:volume}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W(x)\le W(x')$ if $x\pre x'$, and $W(sx)=s^nW(x)$ for $s>0$.
\item $W(x)>0$ if $x\in\inter\cone$, and $W(x)=0$ if $x\in\partial\cone$.
\item A nonzero record $a$ is elementary if and only if the interval $[0,a]$ is totally ordered by $\pre$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $x\pre x'$ then $[0,x]\subset[0,x']$, and $[0,sx]=s[0,x]$.

(b) If $x\in\inter\cone$, then $[0,x]$ contains a ball around $\tfrac12x$. Let $x\in\partial\cone$. There is a linear
functional $\ell'\ne0$ with $\ell'\ge0$ on $\cone$ and $\ell'(x)=0$. For $z\in[0,x]$ we get
$0\le\ell'(z)\le\ell'(x)=0$. So $[0,x]$ lies in the hyperplane $\ker\ell'$.

(c) If $a$ is elementary, then $[0,a]=\{sa:0\le s\le1\}$, as in the proof of Lemma~\ref{lem:basic}(b). This set is
totally ordered. Conversely let $[0,a]$ be totally ordered and let $a=y+z$ with $y,z\in\cone$. For $s,t\in[0,1]$ the
points $sy$ and $t(a-y)$ lie in $[0,a]$, because $a-sy=(1-s)y+(a-y)$ and $a-t(a-y)=y+(1-t)(a-y)$ are records. They are
comparable. Dividing $t(a-y)-sy=ta-(s+t)y$ by $s+t$ we see that for every $\theta\in(0,1)$ we have
$\theta a-y\in\cone$ or $y-\theta a\in\cone$. The sets $\Theta_+=\{\theta\in[0,1]:\theta a-y\in\cone\}$ and
$\Theta_-=\{\theta\in[0,1]:y-\theta a\in\cone\}$ are closed, $1\in\Theta_+$, $0\in\Theta_-$, and they cover $[0,1]$.
Since $[0,1]$ is connected, there is $\theta$ in both. Then $\theta a-y\in\cone\cap(-\cone)=\{0\}$. So $y=\theta a$ and
$z=(1-\theta)a$ with $0\le\theta\le1$, and $a$ is elementary.
\end{proof}

By (c), ``elementary'' is a property of the order alone: a step is elementary if nothing lies between its ends except
a chain.

Let $\rho>0$ and let $\Pi$ be a Poisson process on $E$ with intensity $\rho$ times Lebesgue measure. A point
$y\in\Pi\cap\cone$ is \emph{linked to $0$} if no other point of $\Pi$ lies in $[0,y]$. For a fixed $y\in\cone$ the probability that no point of $\Pi$ lies in $[0,y]$ is $e^{-\rho W(y)}$.
By the Mecke equation \cite[Chapter~4]{LP}, the expected number of points of $\Pi\cap[0,x]$ that are linked to $0$ is
\begin{equation}\label{eq:links}
 L_\rho(x)=\rho\int_{[0,x]}e^{-\rho W(y)}\,\dd y\qquad(x\in\cone).
\end{equation}
This is the expected number of minimal elements of the sample in the interval. We take \eqref{eq:links} as the
definition of $L_\rho$. By Lemma~\ref{lem:volume},
\begin{equation}\label{eq:linkscale}
 L_\rho(sx)=L_{\rho s^n}(x)\quad(s>0),\qquad L_\rho(x)\le L_\rho(x')\ \text{ if }x\pre x',\qquad
 L_\rho(x)=0\ \text{ if }x\in\partial\cone .
\end{equation}
For the first relation substitute $y=sy'$ in \eqref{eq:links}. If $x\in\inter\cone$ then $0<L_\rho(x)<\infty$.

Fix $e\in\inter\cone$. We consider the following condition.
\begin{itemize}[leftmargin=3.6em]
\item[\textup{(L0)}] For every $x\in\inter\cone$ the limit
 \[
  M(x)=\lim_{\rho\to\infty}\frac{L_\rho(x)}{L_\rho(e)}
 \]
 exists and is finite.
\end{itemize}
For $x\in\partial\cone$ the same formula gives $M(x)=0$, by \eqref{eq:linkscale}. So under (L0) the function $M$ is
defined on $\cone$. The condition does not depend on the choice of $e$, and another choice multiplies $M$ by a positive
constant: for $e'\in\inter\cone$ the ratio $L_\rho(x)/L_\rho(e')$ tends to $M(x)/M(e')$, and $M(e')>0$ by
Lemma~\ref{lem:linkbasic} below. \emph{In this section $M$ denotes this function}, the normalised count of links, and not
$\nu([0,x])$. Conditions \Aone{2} and \Atwo{2} will be used for it in the following form.
\begin{itemize}[leftmargin=3.6em]
\item[\textup{(L1)}] There are elementary records $a_0,b_0$ with $a_0+b_0\in\inter\cone$.
\item[\textup{(L2)}] For every elementary record $b$, and for all finite families of elementary records $(a_i)$ and
 $(a'_j)$ with $\sum_ia_i=\sum_ja'_j$,
 \[
  \sum_iM(a_i+b)=\sum_jM(a'_j+b).
 \]
\end{itemize}
Condition (L2) is \Atwo{2} for the function $M$. Condition (L1) is weaker than \Aone{2}: it asks for one pair. In
words: one light signal out and one back span a stretch of positive volume, and the number of links below a step
followed by a probe does not depend on how the step was divided. Nothing is lost by assuming $n\ge2$: for $n=1$ the
cone is a half-line, $L_\rho(x)=1-e^{-\rho x}$, so $M=1$ on the open half-line, and \textup{(L2)} fails when a step is
divided into two halves.

\begin{theorem}[The rule for links]\label{thm:links}
Let $\cone$ be a closed, pointed, generating convex cone in $\R^n$, $n\ge2$, and assume \textup{(L0)},
\textup{(L1)} and \textup{(L2)}. Then $n=4$, and in suitable linear coordinates $(t,z)\in\R\times\R^3$
\[
 \cone=\{(t,z):t\ge|z|\},\qquad M(t,z)=\frac{t^2-|z|^2}{q(e)},\qquad q(t,z)=t^2-|z|^2 .
\]
Conversely, this cone satisfies \textup{(L0)}, \textup{(L1)} and \textup{(L2)} for every $e$ in its interior.
\end{theorem}

No smoothness or strict convexity of the cone is assumed, and no measure on the records is given. The proof has four
steps: the rule gives a bilinear form, as in Lemma~\ref{lem:basic}; the form vanishes on the boundary of the cone
and is positive inside, so the cone is a Lorentz cone of some dimension; in a Lorentz cone of dimension $n$ the count
of links grows like the power $(n-2)/2$ of $q$; and this is compatible with a bilinear form only for $n=4$.

\subsection{Proof of Theorem~\ref{thm:links}}

\begin{lemma}\label{lem:linkbasic}
Assume \textup{(L0)}. Then $M$ is monotone on $\cone$, there is $\gamma\ge0$ with $M(sx)=s^\gamma M(x)$ for all
$x\in\inter\cone$ and $s>0$, and $M>0$ on $\inter\cone$.
\end{lemma}

\begin{proof}
$M$ is monotone by \eqref{eq:linkscale}. Put $m(s)=M(se)$ for $s>0$. Let $x\in\inter\cone$. By \eqref{eq:linkscale},
\[
 \frac{L_\rho(sx)}{L_\rho(e)}=\frac{L_{\rho s^n}(x)}{L_{\rho s^n}(e)}\cdot\frac{L_{\rho s^n}(e)}{L_\rho(e)},
 \qquad \frac{L_{\rho s^n}(e)}{L_\rho(e)}=\frac{L_\rho(se)}{L_\rho(e)} .
\]
As $\rho\to\infty$ the first factor tends to $M(x)$ and the second to $m(s)$. So $M(sx)=m(s)M(x)$. With $x=te$ this
gives $m(st)=m(s)m(t)$. Since $m(1)=1$, we get $m(s)m(1/s)=1$ and $m>0$. The function $m$ is nondecreasing, because $M$
is monotone. A nondecreasing function $m:(0,\infty)\to(0,\infty)$ with $m(st)=m(s)m(t)$ has the form $m(s)=s^\gamma$
with $\gamma\ge0$. Finally let $x\in\inter\cone$. Then $se\pre x$ for some $s>0$, and $M(x)\ge M(se)=s^\gamma>0$.
\end{proof}

\begin{lemma}\label{lem:linkform}
Assume \textup{(L0)} and \textup{(L2)}. There is a unique symmetric bilinear form $T$ on $E$ with
$T(a,b)=M(a+b)$ for all elementary records $a,b$. It is nonnegative on $\cone\times\cone$. If also \textup{(L1)} holds,
then the quadratic form $Q(x)=T(x,x)$ satisfies $Q=0$ on $\partial\cone$ and $Q>0$ on $\inter\cone$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:basic}(a) for $k=2$ uses only that $M$ is a nonnegative function on $\cone$ that satisfies
\Atwo{2}. So it applies to the present function $M$ and gives $T$.

Let $y\in\partial\cone$ and let $y=\sum_ia_i$ be an elementary decomposition. There is a linear functional
$\ell'\ne0$ with $\ell'\ge0$ on $\cone$ and $\ell'(y)=0$. By \textup{(P1)}, $F=\cone\cap\ker\ell'$ is a proper face
that contains $y$. By the definition of a face every $a_i$ lies in $F$. So $a_i+a_j\in F$ for all $i,j$, and
$F\subset\partial\cone$ by \textup{(P3)}. Hence $M(a_i+a_j)=0$ and
\[
 Q(y)=\sum_{i,j}T(a_i,a_j)=\sum_{i,j}M(a_i+a_j)=0 .
\]
Now assume \textup{(L1)} and put $x_0=a_0+b_0$. Since $T\ge0$ on $\cone\times\cone$,
\[
 Q(x_0)=T(a_0,a_0)+2T(a_0,b_0)+T(b_0,b_0)\ge2T(a_0,b_0)=2M(x_0)>0
\]
by Lemma~\ref{lem:linkbasic}. Let $x\in\inter\cone$. By Remark~\ref{rem:cover} there is $s>0$ with $x_0\pre sx$.
Since $T\ge0$ on $\cone\times\cone$, the form $T$ is monotone in each variable on $\cone$. So
\[
 Q(x_0)=T(x_0,x_0)\le T(x_0,sx)\le T(sx,sx)=s^2Q(x),
\]
and $Q(x)>0$.
\end{proof}

\begin{lemma}\label{lem:signature}
Let $\cone$ be a closed, pointed, generating convex cone in $\R^n$, $n\ge2$, and let $Q$ be a quadratic form with $Q>0$
on $\inter\cone$ and $Q=0$ on $\partial\cone$. Then there are linear coordinates $(t,z)\in\R\times\R^{n-1}$ with
$Q=t^2-|z|^2$ and $\cone=\{t\ge|z|\}$.
\end{lemma}

\begin{proof}
Put $U=\{Q>0\}$. The set $\inter\cone$ is open, connected and contained in $U$. It is closed in $U$: if
$x_k\in\inter\cone$ and $x_k\to x\in U$, then $x\in\cone$, and $x\notin\partial\cone$ because $Q(x)>0$. So
$\inter\cone$ is a connected component of $U$.

Choose coordinates in which $Q=\sum_{i\le p}x_i^2-\sum_{p<i\le p+m}x_i^2$. Since $Q$ is positive somewhere, $p\ge1$.
Suppose that $p+m<n$. Then there is $h\ne0$ with $Q(x+sh)=Q(x)$ for all $x$ and all real $s$. For $x\in\inter\cone$
the line $x+\R h$ is a connected subset of $U$ that contains $x$, so it lies in $\inter\cone$. Dividing $x+sh$ by
$|s|$ and letting $s\to\pm\infty$ we get $\pm h\in\cone$. This contradicts pointedness. So $p+m=n$.
Suppose that $p\ge2$. Then $U=\{(u,v)\in\R^p\times\R^m:|u|>|v|\}$ is connected, because $\R^p\setminus\{0\}$ is
connected and the sets $\{v:|v|<|u|\}$ are balls. So $\inter\cone=U$. This set contains $x$ and $-x$, and it is convex,
so it contains $0$. Then $\cone=\R^n$, a contradiction. Hence $p=1$ and $m=n-1$, and $U$ has the two components
$\{\pm x_1>|(x_2,\dots,x_n)|\}$. After replacing $x_1$ by $-x_1$ if necessary, $\inter\cone=\{x_1>|(x_2,\dots,x_n)|\}$.
\end{proof}

\begin{lemma}[Links in Lorentz cones]\label{lem:lorentzlinks}
Let $n\ge2$, $\cone=\{(t,z)\in\R\times\R^{n-1}:t\ge|z|\}$, $q(t,z)=t^2-|z|^2$ and $e_0=(1,0)$. Put $c_n=W(e_0)$ and
$G(\rho)=L_\rho(e_0)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W(y)=c_n\,q(y)^{n/2}$ for $y\in\cone$, and $L_\rho(x)=G(\rho\,q(x)^{n/2})$ for $x\in\inter\cone$.
\item If $n\ge3$, then $\rho^{-(1-2/n)}G(\rho)\to B_n\,\Gamma(1+\tfrac2n)\,c_n^{-2/n}$ as $\rho\to\infty$, where
 $B_n=\sigma_{n-2}/((n-2)2^{n-1})$ and $\sigma_{n-2}$ is the area of the unit sphere in $\R^{n-1}$.
\item If $n=2$, then $G(\rho)=\log\rho+O(1)$ as $\rho\to\infty$.
\end{enumerate}
Consequently \textup{(L0)} holds, with $M(x)=(q(x)/q(e))^{(n-2)/2}$ on $\inter\cone$ if $n\ge3$, and $M=1$ on
$\inter\cone$ if $n=2$.
\end{lemma}

\begin{proof}
(a) The group of linear maps that preserve $q$ and $\cone$ preserves Lebesgue measure, hence $W$ and $L_\rho$. It is
transitive on each set $\{q=c\}\cap\inter\cone$, $c>0$. So $W(y)=W(q(y)^{1/2}e_0)=c_nq(y)^{n/2}$ for
$y\in\inter\cone$; on $\partial\cone$ both sides vanish. In the same way
$L_\rho(x)=L_\rho(q(x)^{1/2}e_0)=L_{\rho q(x)^{n/2}}(e_0)$, by \eqref{eq:linkscale}.

(b) We have $[0,e_0]=\{(t,z):|z|\le t\le1-|z|\}$, and $0\le q\le1$ on this set. Let
$A(s)=|\{y\in[0,e_0]:q(y)\le s\}|$ for $0\le s\le1$. Since $q(t,z)\le s$ means $t\le(|z|^2+s)^{1/2}$,
\[
 A(s)=\sigma_{n-2}\int_0^{1/2}r^{n-2}\Bigl[\min\bigl(1-r,(r^2+s)^{1/2}\bigr)-r\Bigr]\,\dd r .
\]
Now $(r^2+s)^{1/2}-r=s/((r^2+s)^{1/2}+r)\le s/(2r)$. So
\[
 A(s)\le s\,\sigma_{n-2}\int_0^{1/2}\tfrac12r^{n-3}\,\dd r=B_ns ,
\]
and the integral is finite because $n\ge3$. For fixed $r\in(0,\tfrac12)$ the bracket divided by $s$ tends to $1/(2r)$
as $s\to0$. By dominated convergence $A(s)/s\to B_n$. By (a),
\[
 G(\rho)=\rho\int_{[0,1]}e^{-\rho c_ns^{n/2}}\,\dd A(s)
 =\rho\,e^{-\rho c_n}A(1)+\rho\int_0^{\rho c_n}A\bigl((u/(\rho c_n))^{2/n}\bigr)e^{-u}\,\dd u .
\]
Here we integrated by parts, using $A(0)=0$, and substituted $u=\rho c_ns^{n/2}$. We divide by $\rho^{1-2/n}$. The
first term tends to $0$. In the second term, $\rho^{2/n}A((u/(\rho c_n))^{2/n})$ is at most $B_n(u/c_n)^{2/n}$ and
tends to this number. By dominated convergence the second term tends to
$B_nc_n^{-2/n}\int_0^\infty u^{2/n}e^{-u}\,\dd u$.

(c) In the coordinates $u=t+z$, $v=t-z$ we have $q=uv$, $\dd y=\tfrac12\dd u\,\dd v$, $[0,e_0]=[0,1]^2$ and
$c_2=\tfrac12$. So
\[
 G(\rho)=\frac\rho2\int_0^1\!\!\int_0^1e^{-\rho uv/2}\,\dd u\,\dd v=\int_0^1\frac{1-e^{-\rho u/2}}{u}\,\dd u
 =\int_0^{\rho/2}\frac{1-e^{-w}}{w}\,\dd w=\log\rho+O(1).
\]
The last statement follows from (a), (b) and (c): for $x\in\inter\cone$,
$L_\rho(x)/L_\rho(e)=G(\rho q(x)^{n/2})/G(\rho q(e)^{n/2})$. For $n\ge3$ this tends to
$(q(x)/q(e))^{(n/2)(1-2/n)}$, and for $n=2$ it tends to $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:links}]
By Lemmas~\ref{lem:linkform} and~\ref{lem:signature} there is a linear bijection $g$ of $\R^n$ such that $g\cone$ is
the cone of Lemma~\ref{lem:lorentzlinks}. The hypotheses and the function $M$ are carried along by $g$. Indeed, the
volume function of $g\cone$ at $gx$ is $|\det g|\,W(x)$, so the substitution $y=gy'$ in \eqref{eq:links} shows that
the link count of $g\cone$ at $gx$ with density $\rho$ is $L_{\rho|\det g|}(x)$. So the limit in \textup{(L0)} for
$g\cone$, normalised at $ge$, is $M(x)$. The map $g$ sends elementary records to elementary records. So we may assume
that $\cone=\{t\ge|z|\}$.

For $n\ge3$ the elementary records of this cone are the nonzero null vectors; for $n=2$ they are the positive
multiples of $(1,1)$ and $(1,-1)$. Let $a,b$ be elementary with $a+b\in\inter\cone$, as in \textup{(L1)}. Let
$\ip\cdot\cdot$ be the bilinear form of $q$. Then $q(a+b)=2\ip ab>0$. For $s>0$ the record $sa$ is elementary, so by
Lemma~\ref{lem:linkform}
\[
 M(sa+b)=T(sa,b)=s\,T(a,b)=s\,M(a+b).
\]
If $n=2$, Lemma~\ref{lem:lorentzlinks} gives $M(sa+b)=1=M(a+b)$. This is a contradiction for $s\ne1$. If $n\ge3$,
Lemma~\ref{lem:lorentzlinks} gives $M(sa+b)=(2s\ip ab/q(e))^{(n-2)/2}=s^{(n-2)/2}M(a+b)$. So $s^{(n-2)/2}=s$ for all
$s>0$, and $n=4$. Then $M=q/q(e)$ on $\inter\cone$, and on $\partial\cone$ both sides vanish.

Conversely let $n=4$ and $\cone=\{t\ge|z|\}$. Condition \textup{(L0)} holds with $M=q/q(e)$, by
Lemma~\ref{lem:lorentzlinks}. Two null vectors that are not proportional have a sum in $\inter\cone$, so \textup{(L1)}
holds. For elementary records $b$ and $a_i$,
\[
 \sum_iM(a_i+b)=\frac1{q(e)}\sum_i2\ip{a_i}{b}=\frac{2}{q(e)}\,\Bigl\langle\sum_ia_i,\,b\Bigr\rangle ,
\]
which depends on $\sum_ia_i$ only. So \textup{(L2)} holds.
\end{proof}

\subsection{Remarks and a variant}

\begin{theorem}[Null steps]\label{thm:linksnull}
Let $\cone$ be a closed, pointed, generating convex cone in $\R^n$, $n\ge2$. Assume \textup{(L0)} and
\begin{itemize}[leftmargin=3.6em]
\item[\textup{(L2$'$)}] for every $b\in\partial\cone$, and for all finite families $(a_i)$ and $(a'_j)$ in
 $\partial\cone$ with $\sum_ia_i=\sum_ja'_j$, we have $\sum_iM(a_i+b)=\sum_jM(a'_j+b)$.
\end{itemize}
Then the conclusion of Theorem~\ref{thm:links} holds. Conversely the cone $\{t\ge|z|\}$ in $\R^4$ satisfies
\textup{(L0)} and \textup{(L2$'$)}.
\end{theorem}

\begin{proof}
Every $x\in\inter\cone$ is a sum of two elements of $\partial\cone$. To see this, let $a\in\partial\cone$, $a\ne0$,
and $t^*=\sup\{t\ge0:x-ta\in\cone\}$. Then $t^*>0$ because $x$ is an interior point, and $t^*<\infty$ because
otherwise $-a=\lim(x-ta)/t\in\cone$. The record $b=x-t^*a$ is in $\cone$ and not in $\inter\cone$. So every record is
a finite sum of elements of $\partial\cone$. The proof of Lemma~\ref{lem:basic}(a), with decompositions into
elements of $\partial\cone$ in place of elementary decompositions, gives a symmetric bilinear form $T$ with
$T(a,b)=M(a+b)$ for all $a,b\in\partial\cone$. For $y\in\partial\cone$ we get $Q(y)=T(y,y)=M(2y)=0$. For
$x=t^*a+b$ as above,
\[
 Q(x)=Q(t^*a)+2T(t^*a,b)+Q(b)=2M(x)>0
\]
by Lemma~\ref{lem:linkbasic}. Lemma~\ref{lem:signature} applies, and the proof ends as the proof of
Theorem~\ref{thm:links}. For the converse let $n=4$ and $\cone=\{t\ge|z|\}$. For all $a,b\in\partial\cone$, zero
included, $q(a)=q(b)=0$, so $M(a+b)=q(a+b)/q(e)=2\ip ab/q(e)$. This is linear in $a$, so \textup{(L2$'$)} holds, as in
the proof of Theorem~\ref{thm:links}.
\end{proof}

In Theorem~\ref{thm:linksnull} no condition like \textup{(L1)} is needed. The steps are the null steps: pairs of
events that are related but have no volume between them.

\begin{remark}[The count of Theorem~\ref{thm:two}]\label{rem:samemeasure}
Let $n=4$ and $\cone=\{t\ge|z|\}$, and let $\nu=\tfrac{4}{\pi q(e)}\mathbf 1_{t>0}\,\delta(t^2-|z|^2)\,\dd t\,\dd^3z$.
By Theorem~\ref{thm:two} this is the measure on elementary records whose count is $\nu([0,x])=q(x)/q(e)$. By
Theorem~\ref{thm:links} the normalised link intensities
$\lambda_\rho=L_\rho(e)^{-1}\rho\,e^{-\rho W(y)}\,\dd y$ satisfy $\lambda_\rho([0,x])\to q(x)/q(e)=\nu([0,x])$ for
every $x\in\cone$. So the measure of Theorem~\ref{thm:two} need not be given in advance: on intervals it is the limit
of the link intensities of the order. Lemma~\ref{lem:lorentzlinks} also gives the growth of the number of links: in
dimension four, $L_\rho(x)\sim3\sqrt\pi\,N^{1/2}$ with $N=\rho W(x)$ the expected number of sample points in the
interval, because $B_4\Gamma(\tfrac32)c_4^{-1}=3\sqrt\pi$ for $B_4=\pi/4$ and $c_4=\pi/24$. None of this asymptotic
analysis is new. The formula \eqref{eq:links}, the growth $N^{1/2}$ and the constant $3\sqrt\pi$ are in \cite{Barbu1},
and the growth $N^{(n-2)/n}$ in dimension $n$ is known in causal set theory; see \cite[Section~4.1]{BL}. The
convergence of the scaled link probability to a multiple of the retarded kernel is in \cite{Barbu1,Barbu2}; see also
\cite{Johnston}. What Theorem~\ref{thm:links} adds is that the rule, applied to this count, leaves no other cone.
\end{remark}

\begin{remark}[Exponents are not enough]\label{rem:exponent}
The rule is stronger than the growth rate it implies. In dimension four the number of links grows like the square
root of the number of points. The same growth holds in the cone of positive semidefinite real symmetric $3\times3$
matrices, of dimension six. There $W=|[0,\mathbf 1]|\det{}^2$, because $x\mapsto gxg^{\mathsf T}$ has determinant
$(\det g)^4$ on symmetric matrices. The same substitution in \eqref{eq:links} gives
$L_\rho(gxg^{\mathsf T})=L_{\rho(\det g)^4}(x)$, so $L_\rho(x)=L_{\rho\det(x)^2}(\mathbf 1)$ for positive definite $x$. Let $P(s)$ be the fraction of the volume of $[0,\mathbf 1]$ on which $\det\le s$.
Then
\begin{equation}\label{eq:sym3}
 P(s)\le30\,s\quad(0\le s\le1),\qquad P(s)/s\to30\quad(s\to0).
\end{equation}
Indeed, by Weyl's integration formula \cite[Chapter~VI, Section~2]{FK} the eigenvalues $a<b<c$ of a uniform point of
$[0,\mathbf 1]$ have density $180\,(b-a)(c-a)(c-b)$ on $\{0<a<b<c<1\}$; the constant comes from
$\int_{[0,1]^3}\prod_{i<j}|\lambda_i-\lambda_j|\,\dd\lambda=\tfrac1{30}$. For fixed $b<c$ the condition $abc\le s$
restricts $a$ to $[0,\min(b,s/(bc))]$, and $(b-a)(c-a)\le bc$ there. So the integral of $(b-a)(c-a)(c-b)$ over $a$ is at
most $(c-b)s$, and divided by $s$ it tends to $c-b$ as $s\to0$. Since $\int_{0<b<c<1}(c-b)\,\dd b\,\dd c=\tfrac16$, this
gives \eqref{eq:sym3}, the limit by dominated convergence. With \eqref{eq:sym3} in the place of $A(s)\le B_ns$ and
$A(s)/s\to B_n$, the computation of Lemma~\ref{lem:lorentzlinks}(b), with the exponent $2$ in place of $n/2$, gives
\textup{(L0)} with $M=\det/\det e$, and $L_\rho(\mathbf 1)\sim30\,\Gamma(\tfrac32)N^{1/2}=15\sqrt\pi\,N^{1/2}$ for
$N=\rho\,|[0,\mathbf 1]|$. (A numerical check of \eqref{eq:sym3} is in the supplement.) This cone does not satisfy
\textup{(L1)}: its elementary records are the matrices of rank one, and a sum of two of them has rank at most two.
It satisfies \textup{(L2)} only in the trivial way, with $T=0$. It does not satisfy \textup{(L2$'$)}: for $a,b$ of rank
two, $\det(sa+b)=s^2\tr(\operatorname{adj}(a)\,b)+s\tr(a\operatorname{adj}(b))$ is not linear in $s$ in general.
\end{remark}

\begin{remark}[Links at larger sizes]\label{rem:linksizes}
Theorem~\ref{thm:links} is a statement at size two. The link count does not continue the pattern of
Sections~\ref{sec:complex} and~\ref{sec:others} to larger sizes. Two computations show this.

(a) \emph{Complex cones.} Let $\cone=\Herm_k(\C)_+$ with $k\ge2$. Then $W=|[0,\mathbf 1]|\det{}^k$, because
$x\mapsto gxg^*$ has real determinant $|\det g|^{2k}$ on $\Herm_k(\C)$. By Weyl's integration formula the eigenvalues
of a uniform point of $[0,\mathbf 1]$ have a density proportional to $\prod_{i<j}(\lambda_i-\lambda_j)^2$ on $[0,1]^k$,
and the argument for \eqref{eq:sym3} gives a constant $c'>0$ with $P(s)\le c's$ and $P(s)/s\to c'$. As in
Lemma~\ref{lem:lorentzlinks}(b) this gives $L_\rho(\mathbf 1)\sim\mathrm{const}\cdot\rho^{1-1/k}$, and \textup{(L0)}
holds with
\[
 M(x)=\Bigl(\frac{\det x}{\det e}\Bigr)^{k-1}.
\]
For $k=2$ this is the count of Theorem~\ref{thm:links}. For $k\ge3$ it does not satisfy the rule of size $k$. Indeed,
for $a$ of rank one and a sum $B$ of $k-1$ matrices of rank one, $\det(a+B)=\tr(\operatorname{adj}(B)\,a)$ is linear
in $a$, so $M(a+B)$ is homogeneous of degree $k-1$ in $a$; dividing $a$ into two halves multiplies the total by
$2^{2-k}$. So with links as the count, the complex cone of size $k$ obeys the rule of its own size only for $k=2$, whereas with the measure
$\nu_k$ they obey it at every size (Theorem~\ref{thm:complex}). The two counts agree at size two because there every
nonzero boundary record is elementary.

(b) \emph{The real cone of size three.} For positive semidefinite real symmetric $3\times3$ matrices, $M=\det/\det e$
by Remark~\ref{rem:exponent}. For matrices $a,b,c$ of rank one we have $\det(b+c)=0$ and
$\det(a+b+c)=\tr(\operatorname{adj}(b+c)\,a)$, which is linear in $a$. So $\sum_iM(a_i+b+c)$ depends only on
$\sum_ia_i$, and a sum of three matrices of rank one in general position is positive definite. Hence the link count
of this cone satisfies \Atwo{3}, and not in the trivial way. By Theorem~\ref{thm:symmetric} no count given by a
measure on its extreme rays satisfies \Aone{3} and \Atwo{3}; here $\det$ is a count of records of rank two, which are not elementary. Indeed, for positive definite $x$ the map
$(v,w)\mapsto(x^{1/2}v,x^{1/2}w)$ of $\R^3\times\R^3$ has determinant $\det x$, so the Lebesgue measure of the set of
pairs $(v,w)$ with $vv^{\mathsf T}+ww^{\mathsf T}\pre x$ is a constant multiple of $\det x$.

In an irreducible symmetric cone of rank $r$ with Peirce constant $d$ the same computation suggests
$M=(\Delta/\Delta(e))^{d(r-1)/2}$. The link count would then obey the rule of size $r$ exactly when $d(r-1)=2$, that
is, for the four-dimensional Lorentz cone and for the real cone of size three. We have carried this out only in the
cases (a) and (b) and for the Lorentz cones. So the link version of the rule supports the results of this paper at
size two. It does not support the selection of the complex numbers at larger sizes.
\end{remark}

\subsection{Orders that are not flat}

The rule uses sums of steps, so it is a condition on a cone. An order on a manifold has a cone at each point. We use
the setting of \cite[Section~5]{Plane}. A \emph{regular space} $(X,(C_x),<,\mu)$ consists of an open set
$X\subset\R^n$, $n\ge2$, a closed pointed generating convex cone $C_x$ for each $x\in X$ that depends continuously on $x$, a
strict partial order $<$ on $X$ that near each point $x$ lies between the orders of slightly smaller and slightly
larger cones than $C_x$, with a locality condition, and a probability measure $\mu$ with a continuous positive
density \cite[Definition~5.1]{Plane}. Such a space is called \emph{self-similar} here if the order of $m$ random
points of an interval has the same law $D_m$ for almost every interval of positive measure, for every $m$
\cite[condition~(S2)]{Plane}. We say that \emph{the rule holds at $x$} if the cone $C_x$ satisfies \textup{(L0)},
\textup{(L1)} and \textup{(L2)}.

\begin{theorem}[Self-similar orders]\label{thm:selfsimilar}
Let $(X,(C_x),<,\mu)$ be a regular space that is self-similar, and suppose that the rule holds at one point of $X$.
Then $n=4$, every cone $C_x$ is a linear image of $\{t\ge|z|\}\subset\R^4$, and for every $m$ the law $D_m$ is the law
of the order of $m$ independent uniform points of a causal diamond of Minkowski spacetime of dimension $3+1$.

Conversely, let $p,p'\in\R^4$ with $p'-p$ in the interior of $\cone=\{t\ge|z|\}$, let
$X=\{x:x-p\in\inter\cone,\ p'-x\in\inter\cone\}$ with the order $x<y$ if $y-x\in\inter\cone$, the constant cone field
and normalised Lebesgue measure. Then $X$ is a regular self-similar space and the rule holds at every point.
\end{theorem}

\begin{proof}
Let $x_0$ be a point at which the rule holds. By Theorem~\ref{thm:links}, $n=4$ and $C_{x_0}$ is a linear image of
$\{t\ge|z|\}$. By \cite[Theorem~5.12]{Plane} there is a cone $K$ such that every $C_x$ is a linear image of $K$ and
$D_m$ is the law of the order of $m$ independent uniform points of an interval of the flat order of $K$. Taking
$x=x_0$ we see that $K$ is a linear image of $\{t\ge|z|\}$. These laws do not change under linear bijections.

For the converse, the conditions of \cite[Definition~5.1]{Plane} are checked as follows. The cone field is constant,
the order relation is an open subset of $X\times X$, and the density is constant; so the conditions on the cone field,
on measurability and on the measure hold. The order is the flat order
of a constant cone, so it lies between the orders of every smaller and every larger cone. If $y<w<z$, then $w$ lies
in the flat interval of $y$ and $z$, whose diameter is at most a constant times $|z-y|$; this is the locality
condition. For $x<y$ in $X$ the interval of $X$ between them is the whole flat interval, because the flat interval
of $x,y$ is contained in that of $p,p'$. Any two flat intervals of $\cone$ are images of one another under a map
$v\mapsto\lambda\Lambda v+w$ with $\lambda>0$ and $\Lambda$ a linear map that preserves $q$ and $\cone$. Such a map
preserves the order and multiplies Lebesgue measure by $\lambda^4$. So all intervals have the same laws. The rule
holds by Theorem~\ref{thm:links}.
\end{proof}

The theorem joins two results. In \cite{Plane} it is shown that a regular self-similar space has one homogeneous cone
at all its points, and that its law is the law of this cone. Theorem~\ref{thm:links} says which cone it is once the
rule holds at a single point. The conclusion is about the cones and about the law of the space. We do not show that
$X$ is isometric to a region of Minkowski space. The rule is imposed on a tangent cone because it uses sums of steps,
which a flat order has and a general order does not.

In a regular self-similar space condition \textup{(L0)} can be read on $X$ itself. Take a Poisson sample of intensity
$\rho\mu$ and a pair $x<y$. The number of sample points in the interval $(x,y)$ is Poisson with mean
$N=\rho\,\mu((x,y))$. Given their number $m$, they are independent with law $\mu(\,\cdot\mid(x,y))$. A sample point of
the interval is linked to $x$ exactly if it is minimal among the sample points of the interval. So the expected number
of links from $x$ into the interval is
\[
 F(N)=\sum_{m\ge0}e^{-N}\frac{N^m}{m!}\,\mathbf E_{D_m}\bigl[\text{number of minimal elements}\bigr]
\]
for every pair whose sample laws are $D_m$, that is, for almost every pair. The function $F$ depends only on the laws
$D_m$. For the flat order of the cone $K$ the same computation gives $L_\rho(x)=F(\rho W(x))$. So \textup{(L0)} says
that $F(\lambda N)/F(N)$ converges as $N\to\infty$ for every $\lambda>0$.

Without self-similarity the rule must be assumed at every point, and then it gives a Lorentzian metric.

\begin{corollary}[A Lorentzian metric]\label{cor:metric}
Let $X\subset\R^n$ be open and let $x\mapsto C_x$ be a map from $X$ to closed, pointed, generating convex cones that is
continuous for the Hausdorff distance of the sets $C_x\cap S^{n-1}$. Suppose that the rule holds at every point. Then
$n=4$, and there is a continuous field $x\mapsto g_x$ of quadratic forms of signature $(1,3)$ on $X$ such that
$\{v:g_x(v)\ge0\}=C_x\cup(-C_x)$ for every $x$. It is unique up to multiplication by a positive continuous function.
For every continuous function $\varrho>0$ on $X$ there is exactly one such field with $|\det g_x|=\varrho(x)^2$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:links}, $n=4$, and for each $x$ there is a quadratic form $Q_x$ of signature $(1,3)$ that is
positive on $\inter C_x$ and zero on $\partial C_x$. Then $\{Q_x\ge0\}=C_x\cup(-C_x)$.

\emph{Uniqueness at a point.} Let $Q'$ be a quadratic form on $\R\times\R^3$ that vanishes on the boundary of
$\{t\ge|z|\}$. For every unit vector $\omega\in\R^3$,
$Q'(1,\omega)=Q'_{00}+2\sum_iQ'_{0i}\omega_i+\sum_{i,j}Q'_{ij}\omega_i\omega_j=0$. Replacing $\omega$ by $-\omega$ gives
$Q'_{0i}=0$. Then $\sum_{i,j}Q'_{ij}\omega_i\omega_j=-Q'_{00}$ for all unit vectors $\omega$, so
$Q'_{ij}=-Q'_{00}\delta_{ij}$. Hence $Q'=Q'_{00}\,q$. The same holds for every linear image of this cone. Now let $g$
be a quadratic form with $\{g\ge0\}=C_x\cup(-C_x)$. It vanishes on $\partial C_x$. Indeed, a boundary point $v\ne0$ of
$C_x$ does not lie in the closed set $-C_x$, and it is a limit of points outside $C_x$. These points eventually lie
outside $C_x\cup(-C_x)$, where $g<0$. So $g(v)\le0$, and $g(v)\ge0$ because $v\in C_x$. Hence $g=\lambda Q_x$, and
$\lambda>0$, because for $\lambda\le0$ the set $\{g\ge0\}$ is not $C_x\cup(-C_x)$.

\emph{Continuity.} Fix a norm on the space of quadratic forms and put $P_x=Q_x/\|Q_x\|$. Let $x_k\to x$ in $X$. Pass
to a subsequence along which $P_{x_k}\to P'$; then $\|P'\|=1$. Since $C_{x_k}\to C_x$, every $v\in\inter C_x$ lies in
$C_{x_k}$ for large $k$, and every $v\in\partial C_x$ is a limit of vectors $v_k\in\partial C_{x_k}$. For the first
claim, suppose that $v\in\inter C_x$ and $v\notin C_{x_k}$ for infinitely many $k$. For these $k$ there is a linear
functional $\xi_k$ of norm one with $\xi_k\ge0$ on $C_{x_k}$ and $\xi_k(v)\le0$. Along a subsequence $\xi_k\to\xi$.
Every unit vector of $C_x$ is a limit of unit vectors of $C_{x_k}$, so $\xi\ge0$ on $C_x$, and $\xi(v)\le0$. But a
nonzero linear functional that is nonnegative on $C_x$ is positive on $\inter C_x$. For the second claim, let
$v\in\partial C_x$, $v\ne0$, and $\delta>0$. Take $w\notin C_x$ with $|w-v|<\delta$, and $u_k\in C_{x_k}$ with
$u_k\to v$. For large $k$ we have $w\notin C_{x_k}$; otherwise the distance of $w/|w|$ from $C_x$ would be at most the
Hausdorff distance of the two cones on the sphere, which tends to $0$, and $C_x$ is closed. The segment from $u_k$ to
$w$ then contains a boundary point $v_k$ of $C_{x_k}$, and $|v_k-v|<\delta$ for large $k$. Now let $\delta\to0$. Hence
$P'\ge0$ on $C_x$ and $P'=0$ on $\partial C_x$. By the uniqueness step, $P'=\lambda Q_x$ with $\lambda\ge0$, and
$\|P'\|=1$ gives $P'=P_x$. So $P_{x_k}\to P_x$ for the whole sequence, and $x\mapsto P_x$ is continuous.

\emph{The fields.} The fields with the stated property are the fields $g_x=f(x)P_x$ with $f>0$, and $g$ is continuous
if and only if $f$ is. Since $|\det(fP_x)|=f^4|\det P_x|$ and $\det P_x\ne0$ depends continuously on $x$, there is
exactly one continuous $f>0$ with $|\det g_x|=\varrho(x)^2$.
\end{proof}

With a density $\varrho$ the corollary gives a continuous Lorentzian metric whose light cones are the given cones and
whose volume element is $\varrho$. Its curvature is not restricted by the rule.

\section{An open question}\label{sec:open}

\begin{question}\label{q:converse}
Let $k\ge3$, and let $(\cone,\nu)$ be as in Section~\ref{sec:setting} and satisfy \Aone{k} and \Atwo{k}. Is $\cone$
linearly isomorphic to $\Herm_k(\C)_+$, with $\nu$ a positive multiple of $\nu_k$?
\end{question}

The answer is yes for $k=2$, by Theorem~\ref{thm:two}, because $\Herm_2(\C)_+$ is the four-dimensional Lorentz cone.
It is yes for every $k$ if $\cone$ is a symmetric cone, by Theorem~\ref{thm:symmetric}. We do not know a
counterexample.

Lemma~\ref{lem:basic} gives some information for arbitrary cones: the form $T$, the fact that the size is forced, and
the vanishing of the count on the boundary. The next statement adds that the count is a polynomial on the records
that are pools of at most $k$ elementary records.

\begin{proposition}\label{prop:poly}
Assume \Atwo{k}, and let $x$ be a sum of at most $k$ elementary records. Then $M(x)=T(x,\dots,x)/k!$, where $T$ is the
form of Lemma~\ref{lem:basic}.
\end{proposition}

\begin{proof}
Let $x=a_1+\dots+a_m$ with elementary $a_i$ and $m\le k$. If $m=0$ then $x=0$, and both sides are zero, because
$M(0)=\nu(\{0\})=0$. Let $m\ge1$. Since $T$ is $k$-linear,
\[
 T(x,\dots,x)=\sum_fT(a_{f(1)},\dots,a_{f(k)})=\sum_fM(a_{f(1)}+\dots+a_{f(k)}),
\]
where $f$ runs over all maps from $\{1,\dots,k\}$ to $\{1,\dots,m\}$, and the second equality is
Lemma~\ref{lem:basic}(a). If $f$ is not injective, some $a_i$ occurs at least twice in $a_{f(1)}+\dots+a_{f(k)}$.
A positive multiple of an elementary record is elementary, so this sum is a sum of fewer than $k$ elementary records,
and its count is zero by Lemma~\ref{lem:basic}(b). If $m<k$, no $f$ is injective, so $T(x,\dots,x)=0$; and $M(x)=0$
by Lemma~\ref{lem:basic}(b). If $m=k$, there are $k!$ injective maps $f$, and each of them gives
$M(a_1+\dots+a_k)=M(x)$.
\end{proof}

For $k=2$, Step~2 of the proof of Theorem~\ref{thm:two} shows that every interior record is a sum of two elementary
records, and then identifies the quadratic form. For $k\ge3$ two things are missing.

\begin{itemize}
\item We do not know that every record is a sum of at most $k$ elementary records. For $\Herm_k(\C)_+$ this is the
spectral theorem. For a general cone, Carath\'eodory's theorem gives only $n$ elementary records. Without this, the
count is known to be a polynomial only on part of the cone.
\item We do not know how to identify the polynomial $T(x,\dots,x)$ with a determinant, or to show that $n=k^2$. A
recent theorem on hyperbolic polynomials \cite{Wei} characterizes the complex determinant by a bound on the dimension,
but it needs two inputs that we cannot derive from the rule; see Section~\ref{sec:related}.
\end{itemize}

A natural family to test next is that of homogeneous convex cones that are not self-dual, whose Riesz distributions
are treated in \cite{Gin}. We have not examined them.

\section{Related work}\label{sec:related}

We have not found Theorem~\ref{thm:two}, Theorem~\ref{thm:symmetric} or the rule \Atwo{k} itself in the literature we
searched. The search covered abstracts and, where noted, full texts. Works of which we read only the abstract are marked
(abstract). Many of the works cited are recent preprints, and we have not checked their proofs.

\subsection*{Dimension four and the light cone from counting}

The closest results to Theorems~\ref{thm:two} and~\ref{thm:links} are in two preprints of Barbu, both dated 27 December 2026 and
posted before this paper. Theorem~\ref{thm:two} was obtained without knowledge of them; Section~\ref{sec:links} was written after reading them. In \cite{Barbu1}, $K\subset\R^d$ is a compact convex body whose boundary,
for $d\ge2$, is $C^3$ with strictly positive Gaussian curvature. Points of $\R\times\R^d$ are ordered by the cone over $K$ and
sprinkled by a Poisson process of intensity $\rho$. Let $N$ be the number of sprinkled points inside the interval from $0$ to
$q$, and $Q_2$ the number of paths of two direct links from $0$ to one of them. The theorem says that there is one constant
$0<b<\infty$ with $Q_2/N\to b$ in probability as $\rho\to\infty$, for every fixed $q$ in the open cone, if and only if $d=3$ and
$K$ is an ellipsoid; then $b=3\pi$. In \cite{Barbu2} the mean number of two-link paths to a uniformly chosen destination on a
time section has, for such $K$, a finite positive limit exactly when $d=3$, and the limit is at most $3\pi$, with equality exactly
for ellipsoids. For bodies symmetric about the origin a second bound is proved for a central destination, and for polytopes
both limits are zero. A third theorem of \cite{Barbu2} characterizes ellipsoids in every dimension, without smoothness, by a
condition on radar readings; it leaves the dimension open. The author states that the choice of two links is a premise.

Theorem~\ref{thm:two} differs in its hypothesis, which is an exact identity and not a limit for a random order; in its cones,
which are arbitrary closed pointed generating cones; and in its unknown, which includes a measure on the extreme rays. In
\cite{Barbu1} the limiting measure $m$ on the boundary of the cone is determined by $K$. Our conclusion identifies the unknown
measure with the retarded wave kernel. That kernel also appears in \cite{Barbu1,Barbu2}: when $K$ is the unit ball of $\R^3$,
the scaled link probability tends to a multiple of the retarded kernel $K_0$, and $K_0*K_0=\mathbf 1_{\cone}/(8\pi)$ gives
$b=3\pi$.

Theorem~\ref{thm:links} is closer still to \cite{Barbu1}. The objects are the same, and for the cones of his class the expected
number of links and its limit measure are computed there. The criterion differs, and so does the class of cones: ours is an
additivity rule for the one-link count, with no regularity assumed. Outside his class his criterion need not single out the
light cone. For the cone of positive semidefinite real symmetric $3\times3$ matrices, of dimension six, the number of links grows
like the square root of the number of points (Remark~\ref{rem:exponent}). A computation at the level of expectations, which is
not written out in this paper, gives for the expected number of two-link paths divided by the expected number of points the
finite positive limit $45\pi$, the same for every interval; the same computation gives the value $3\pi$ of \cite{Barbu1} for the
light cone. We have not shown that the ratio itself converges in probability. This cone fails \textup{(L1)} and
\textup{(L2$'$)} (Remark~\ref{rem:exponent}). On the other hand its link count satisfies the rule
of size three (Remark~\ref{rem:linksizes}).

Behind both results is the fact that the two-fold convolution of the invariant measure on the null cone is a constant multiple
of $\mathbf 1_{\cone}$ only in $3+1$ dimensions. In \cite{Barbu1} the dimension is fixed first, by the power of the density in the
two-link count, and the proof then passes through $m*m=b\,\mathbf 1_{\cone}$ for an unknown body. The measure of
Theorem~\ref{thm:two} satisfies an equation of this form, although our proof does not use it. The fact can be read off from the distributions of M.~Riesz
\cite{Riesz} in the form given by Kolk and Varadarajan \cite{KV}: in total dimension $n$ the invariant measure is a multiple of
$R_{n-2}$, one has $R_s*R_t=R_{s+t}$, and $R_n$ is a multiple of $\mathbf 1_{\cone}$, so $2(n-2)=n$ is needed. Foschi computes the
constant in $3+1$ dimensions \cite[Lemma~5.2]{Foschi} and its three-fold analogue in $2+1$ dimensions
\cite[Lemma~6.2]{Foschi}.

Other order statistics of random points single out the Lorentz cone but not its dimension: Kaneko \cite{Kaneko} among products
of irreducible symmetric cones of dimension at least two, TI \cite{TI} among all open convex cones with pointed closure in a
fixed dimension, and Ma \cite{Ma} through chain counts. Vignali \cite{Vignali} (abstract) characterizes homogeneous cones
in this way. Henry \cite{Henry} obtains the four-dimensional Lorentz cone without counting, from a homogeneous potential with
Hessian determinant $-1$ and zero scalar curvature together with a composite system that has reversible entangling dynamics.
Johnston \cite{Johnston} found that in $3+1$ dimensions the scaled link probability of a sprinkling tends to a multiple of the
retarded massless propagator. Knuth and Bahreyni \cite{KB} quantify the intervals of a partially ordered set by projection onto
chains, and show that consistency with the additivity of joined intervals leads to the Minkowski form and the Lorentz
transformations; they state that these assumptions do not fix the number of space dimensions. Gudder \cite{Gudder} uses patterns of four in a growth model for causal sets to motivate a
four-dimensional discrete manifold.

\subsection*{$3+1$ dimensions and complex quantum theory together}

This paper is not the first to obtain both $3+1$ dimensions and complex quantum theory from a single starting point. Skilling and Knuth
\cite{SK} argue that associativity, commutativity and distributivity, applied to pairs of numbers that encode quantity and
uncertainty, lead to complex amplitudes, the Born rule and $3+1$-dimensional relativistic spacetime. Their starting point is
the algebra of pairs, not a cone with a measure. Their three space dimensions come from the Pauli matrices of a two-state system.
The argument is not given as theorems, and real and quaternionic amplitudes are not compared. Ungarish \cite{Ung} assumes that
the symmetries of the state cone carry any faithful state to any other, so that none is a privileged reference, and that any two
distinct faithful states determine a continuous reversible change that fixes both, moves something whenever it can, and composes
along a line of states. A two-outcome system is then the classical bit or the complex qubit, whose state cone is the Lorentz cone
of dimension $3+1$, and the systems with symmetric state cones are the direct sums of classical and complex quantum systems. That
this cone is the light cone at an event is a separate identification there. The second statement ranges over the same Jordan
algebras as Theorem~\ref{thm:symmetric}, and the first excludes the same Lorentz cones as Corollary~\ref{cor:candidates}; but
the principle concerns flows between states and involves no counting identity, and it also allows classical systems.

The following works assume one of the two structures, or part of it. M\"uller and Masanes \cite{MM} assume $d$ spatial dimensions
and systems that carry minimal directional information, with local tomography and a continuous reversible interaction, and
derive $d=3$ and quantum theory on two qubits. Fullwood, Vedral and Guzm\'an-Gonz\'alez \cite{FVG} start from the complex qubit
and derive the action of $\mathrm{SO}^+(1,3)$ on it from preservation of linear entropy.
Zaj{\fontencoding{T1}\selectfont\k{a}}c \cite{Zajac} starts from $\C^2$ and identifies the choice of a Hermitian inner product with
the choice of a time axis, and the Born rule with a projection onto it. The IFO series \cite{IFO} models records as positive
$2\times2$ complex Hermitian matrices, calls the matrices $qq^\dagger$ elementary records and adds records received together, the
same words that we use in Section~\ref{sec:setting}. There these properties are axioms, and the authors state that dimension
$3+1$ is assumed through them. Hance \cite{Hance} (abstract) counts mutually unbiased two-outcome questions: two-level systems of
real, complex and quaternionic quantum theory allow two, three and five. What is counted there is questions, not elementary
records below a given one. Arai, Ono and Umekawa \cite{AOU} (abstract) characterize complex quantum theory with superselection
rules by conditions on an entropy defined from maximally refined observables.

\subsection*{Riesz distributions, Jordan algebras and hyperbolic polynomials}

The analytic facts behind Sections~\ref{sec:complex} and~\ref{sec:others} are classical. Euclidean Jordan algebras were
classified by Jordan, von Neumann and Wigner \cite{JNW}; their cones and Riesz distributions are treated in \cite{FK}. The
distributions $R_\alpha$ of a simple Euclidean Jordan algebra with determinant $\Delta$ satisfy $R_0=\delta$,
$\Delta(\partial)R_\alpha=R_{\alpha-1}$ and $\Lap R_\alpha=\Delta^{-\alpha}$; see \cite[Theorem~3.2]{Sokal}. Gindikin \cite{Gin}
determined the $\alpha$ for which $R_\alpha$ is a positive measure. Sokal \cite{Sokal} gives an elementary proof of a stronger
statement for complex measures, and Scott and Sokal \cite[Theorem~1.4]{SS} restate the result as complete monotonicity of
$\Delta^{-\beta}$. According to Muro \cite{Muro}, Gindikin \cite{Gin} and Atiyah, Bott and G\aa rding \cite{ABG} noted that on
complex Hermitian matrices the fundamental solution of a power $\det(\partial)^j$ is supported on positive semidefinite matrices
of rank at most~$j$; Muro determines the exact supports in the real, complex and quaternionic cases. So
Theorem~\ref{thm:complex}(iv) is classical, and the last step in the proof of Theorem~\ref{thm:symmetric} is an application of
Gindikin's theorem, or of the direct computation in Remark~\ref{rem:elementary}. What we add is the passage from the rule
to $\Lap\nu=K\Delta^{-1}$.

Wei \cite{Wei} studies hyperbolic polynomials. Let $p$ be a homogeneous hyperbolic polynomial of degree $m\ge2$ in $n\ge2$
variables, positive on its hyperbolicity cone, and suppose that the closure of this cone contains no line.
Theorem~7.2 of \cite{Wei} says: if $\alpha>0$ and $p^{-\alpha}$ is completely monotone on the cone, then
$n\le m+\alpha m(m-1)$, with equality exactly when, up to a positive scalar and an invertible real linear change of variables, $p$
is the determinant of a simple Euclidean Jordan algebra of rank $m$ and $\alpha=d/2$, where $d$ is its Peirce constant. For
$\alpha=1$ this reads $n\le m^2$, with equality only for the determinant on $\Herm_m(\C)$. The source is an arXiv preprint whose
author states that it was produced with substantial use of AI language models and that the author has checked the proofs.

This theorem does not by itself settle whether, for $k\ge3$, the size-$k$ rule forces the complex Hermitian cone when no family
of cones is assumed. To use it with $m=k$ and $\alpha=1$ one needs two facts that we do not know how to derive from \Aone{k} and
\Atwo{k}. First, $\Lap\nu$ must be the reciprocal of a homogeneous polynomial of degree $k$. Lemma~\ref{lem:basic} shows only that
$M(x)$ equals the polynomial $T(x,\dots,x)/k!$ when $x$ is a sum of at most $k$ elementary records, and even equality on all of
$\cone$ would give $\Lap\nu$ only as a quotient of two Laplace transforms. Second, one needs $n=k^2$, because the theorem bounds
the dimension from above and identifies the cone only in the case of equality.

\subsection*{Counts and volumes as quantum probabilities}

If a pure state is uniformly distributed on the unit sphere of $\C^k$, its outcome probabilities in a fixed basis are uniformly
distributed on the simplex. Wootters \cite{Woot}, who credits S\'ykora \cite{Sykora}, notes that this depends on the
complex field and asks whether it has a foundational meaning. \.Zyczkowski and Sommers \cite{ZS} compute the measures on density
matrices induced by partial trace from uniformly distributed pure states; for $k\times k$ matrices and an environment of dimension
$K\ge k$ the density is proportional to $\det(\varrho)^{K-k}$. Other works write a Born probability as a ratio of measures. For
Mandolesi \cite{Mand} (abstract) it is the factor by which Lebesgue measure on the complex line of a state contracts under
projection to an eigenspace. For Blore \cite{Blore} (abstract) it is the Fubini--Study volume of a region of projective space that
depends on the state. Stoica \cite{Stoica} obtains it as a limit of counting basis vectors of a continuous basis. In these works
the complex Hilbert space is given. In Theorem~\ref{thm:complex}(iii) the probabilities are ratios of counts of elementary records,
and Theorem~\ref{thm:symmetric} uses the additivity of these counts to single out the complex case among symmetric cones.

\section{Checks and status}\label{sec:status}

\subsection*{Numerical checks}

The script \texttt{checks/check\_rule.py} tests the formulas of Sections~\ref{sec:complex} and~\ref{sec:others}. It uses
only the Python standard library and a fixed random seed. These checks test formulas and computations. They do not
test the proofs.

\begin{itemize}
\item \emph{The rule, in exact rational arithmetic.} For $k=2,3,4$ and random vectors with rational entries, the script
compares the two sides of \Atwo{k} for two different elementary decompositions of the same record, using the count
$\omega_{dk}|\det_\R V|$ of Proposition~\ref{prop:lists}. Over $\C$ the two sides agree exactly. Over $\R$ they differ
by a relative amount of $0.40$, $0.32$, $0.36$, and over $\HH$ by $0.82$, $0.49$, $0.42$, for $k=2,3,4$. Doubling one
elementary record multiplies the count by $2^{d/2}$ in every case.
\item \emph{The count formula, from the definition.} The volume of $\{z:q(z)\pre VV^*\}$ is estimated by uniform
sampling and compared with $\omega_{dk}|\det_\R V|$, for $(k,\D)=(2,\R)$, $(2,\C)$, $(3,\R)$, $(3,\C)$ and $(2,\HH)$.
The deviations are $-0.91$, $+1.15$, $+0.29$, $+0.37$ and $+0.01$ standard errors; the last case has about $15{,}000$
accepted samples and the others between $6{,}000$ and $140{,}000$.
\item \emph{Born fractions, in exact arithmetic.} For $k=3,4$ and rational unitary frames, the counts of
Theorem~\ref{thm:complex}(iii) equal $(\pi^k/k!)\ip{e_i}{Xe_i}$, and their sum over the frame is $(\pi^k/k!)\tr X$.
\item \emph{The two computations that force $d=2$.} By finite differences, the operator $P$ of
Remark~\ref{rem:elementary} applied to $1/\theta$ at the identity gives $1-d/2$ for $d=1,2,4,8$, and the wave operator
applied to $1/(s^2-|w|^2)$ at $(1,0)$ gives $6-2(n-1)$ for $n=2,\dots,6$. The first is zero only for $d=2$ and the second
only for $n=4$.
\item \emph{Links} (Section~\ref{sec:links}). The scripts \texttt{links\_check.py} and \texttt{links\_mc\_rerun.py}
compute the link count \eqref{eq:links} of the Lorentz cones of dimension $2$ to $6$ by quadrature and compare its
growth with Lemma~\ref{lem:lorentzlinks}, including the constant $3\sqrt\pi$ in dimension four. They compare the
formula with direct counts in simulated Poisson samples. The script \texttt{sym3\_check.py} checks the two integrals
behind \eqref{eq:sym3} in exact arithmetic and computes $P(s)/s$ by quadrature for $s$ from $10^{-1}$ to $10^{-6}$; the
values stay below $30$ and rise to $29.84$. A simulation in \texttt{links\_check.py} agrees with them.
\end{itemize}

\subsection*{Machine checks}

Seven Lean~4 files (Lean 4.19.0 with Mathlib) were written with the draft of 19 December 2026. They check selected
steps. They do not check Theorem~\ref{thm:two} as a whole, and nothing in Sections~\ref{sec:setting},
\ref{sec:others}, \ref{sec:spacetime} and~\ref{sec:links}, and nothing for $k\ge3$, is formalized. Three of the files bear on this paper.
The file \texttt{Area} checks, for $2\times2$ complex matrices, that $\det q(v)=0$, that the polar form of the
determinant at $q(v),q(w)$ is the Gram determinant of $v,w$, that pair totals depend only on the two pooled records, that
$I-q(u)$ is positive semidefinite exactly when $|u|\le1$, and the real Jacobian of the map that carries the unit ball to
$\{z:q(z)\pre q(v)+q(w)\}$. The file \texttt{Laplace} checks the dimension step of Theorem~\ref{thm:two}: if the wave
operator in $d$ space dimensions annihilates $c/(t^2-|x|^2)$ with $c>0$, then $d=3$. The file \texttt{Scaling} checks a
count of scaling exponents that gives the same dimension. On 2 January 2027 the files were compiled again. Six of the
seven compile with warnings treated as errors, and the theorems whose axioms they print depend only on
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The seventh file, \texttt{Pulse}, which concerns
the retarded solution, was not recompiled, because one library module it imports was not available on the machine
used.

\subsection*{Status of the proofs}

Theorem~\ref{thm:two}, Proposition~\ref{prop:qubit} and Corollary~\ref{cor:faces} go back to a draft of 19 December
2026. Its proofs were read line by line by two AI systems, one of which was given the text and nothing else. No error
was found, and two gaps in the proof of the corollary were filled. Sections~\ref{sec:setting} and~\ref{sec:two} of this
paper were rewritten from that draft with the omitted steps written out. Sections~\ref{sec:complex},
\ref{sec:others}, \ref{sec:spacetime} and~\ref{sec:open} were written on 2 January 2027. These six sections were then
read line by line by an AI system other than the ones that drafted them. Two further AI referees then read the proofs,
each given only the text: one read Sections~\ref{sec:setting} and~\ref{sec:two}, the other the four later sections.
Each re-derived the statements and constants of its sections and tried to construct counterexamples. Neither found an
error in a statement or a proof. Between them they listed fifteen places where a step needed a justification, a
citation or more exact wording; the largest were the uniqueness of a measure with a given Laplace transform in Step~3
of the proof of Theorem~\ref{thm:two}, and condition~(6) of Proposition~\ref{prop:spacetime}, which as first stated did
not exclude equations with variable coefficients. All fifteen were addressed.

Section~\ref{sec:links} was written afterwards, on 2 January 2027, by one AI system. Theorems~\ref{thm:links},
\ref{thm:linksnull} and~\ref{thm:selfsimilar} were first written as a separate note, which an AI referee read with
only the text. It found no error, re-derived the constants, confirmed by simulation the growth exponents and the
failure of the rule in dimensions $3$ and $5$, and tested the statements on more than ten other cones. Then a final AI
referee read the whole paper, Section~\ref{sec:links} first, again with only the text. It found no error in any
statement or proof. It found five gaps and supplied the missing arguments, which are now in the text: two in the
proof of Corollary~\ref{cor:metric}, one in Remark~\ref{rem:exponent}, one in the discussion after
Theorem~\ref{thm:selfsimilar}, and one in Step~3 of the proof of Theorem~\ref{thm:two}. It also found that three
sentences of the abstract and the Introduction had dropped a hypothesis, namely \Aone{k} or condition \textup{(L1)};
they are corrected. The passages written or changed after this reading, twelve in all, were then read by one more AI referee, again with
only the text. It found no error in any theorem, lemma, proof or constant, and it recomputed the constants of
Remarks~\ref{rem:exponent} and~\ref{rem:linksizes}. It found that the Introduction had not said that $\nu$ is
nonzero, eight places where a sentence of the abstract or the Introduction was less exact than the theorem it
summarises, and four small gaps: the joint continuity needed for Osgood's lemma in Step~3 of the proof of
Theorem~\ref{thm:two}, one line in Remark~\ref{rem:exponent}, and two sentences of Remark~\ref{rem:linksizes}. All
are corrected. By two derivations and by quadrature it confirmed, at the level of expectations, the value $45\pi$
quoted in Section~\ref{sec:related}. The sentences changed in response to this last reading have been checked only by
the AI system that wrote them. The statement of Remark~\ref{rem:linksizes} about the real cone of size three was
found by the AI reader of the related work.

The facts (F1) to (F6) on symmetric cones are quoted from the literature and were not re-proved. Remark~\ref{rem:elementary}
removes the dependence of Theorem~\ref{thm:symmetric} on (F6). The injectivity of the Laplace transform on tempered
distributions supported in a cone is quoted from \cite{Schw} on the authority of \cite{Sokal}, where it is used in the
same way; we did not consult \cite{Schw} itself. The Mecke equation is quoted from \cite{LP}, and Weyl's integration
formula from \cite{FK}. Theorem~\ref{thm:selfsimilar} rests on \cite[Theorem~5.12]{Plane}, a preprint by the same
author whose proofs have been refereed by AI systems only; that theorem uses two theorems of the preprint
\cite{Vignali}. The statements about related work in Section~\ref{sec:related} rest on the parts of each source that we
read; works of which only the abstract was read are marked there. The preprints \cite{Barbu1}, \cite{Barbu2},
\cite{Ung} and \cite{SK} were read in full by an AI reader, which compared their statements with ours; no human has
checked the comparison.

AI systems found, wrote and refereed the proofs. No human expert has read them.



\end{document}